\documentclass[11pt]{amsart}
\usepackage[hmargin=0.94in,vmargin=0.80in]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype,xcolor}
\definecolor{ink}{HTML}{1E405D}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Motivic monodromy at high-order poles},
pdfauthor={}]{hyperref}
\allowdisplaybreaks[2]
\AtBeginDocument{\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\DeclareMathOperator{\divi}{div}

\newcommand{\Q}{\mathbb Q}
\newcommand{\dlog}{d\!\log}
\DeclareMathOperator{\ord}{ord}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Gm}{\mathbb G_m}

\newcommand{\muh}[1]{[\mu_{#1}]}
\newcommand{\dd}{\mathrm d}

\newcommand{\HHH}{\mathbb H}
\DeclareMathOperator{\Res}{Res}
\title[Monodromy at high-order poles]{Monodromy conjecture at high-order poles and for surfaces in threefolds}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{14 December 2026}
\usepackage{booktabs,tabularx}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\begin{document}

\begin{abstract}
Let \(f\) define a hypersurface in a smooth complex variety of dimension
\(n\geq3\). We prove that a pole of order at least \(n-2\) of the
motivic zeta function is a root of the local
Bernstein--Sato polynomial. This proves the monodromy conjecture for surfaces in threefolds.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Which factors of the resolution formula for motivic zeta functions are necessary?}
Let \(x\) be a point of a hypersurface \(f=0\) in a smooth complex
algebraic variety \(X\) of dimension \(n\geq3\). We assume that \(f\)
is regular near \(x\) and that its germ is nonzero. A log resolution
makes \(f\) a monomial times a unit in local coordinates. If a
component occurs with multiplicity \(N\) and the Jacobian of the
resolution vanishes to order \(\nu-1\) along it, the
Denef--Loeser formula \cite{DL} supplies the denominator factor
\[
                        1-L^{-\nu}T^N ,
                 \qquad L=[\mathbb A^1]
\]
in a raw log resolution formula for the motivic zeta function of $f$.
The ratio \(q=\nu/N\) gives the candidate pole \(-q\).
Which of these factors can one remove, and how many copies of the
others must one keep?

Even a smooth surface in three-space illustrates the issue.
Take \(f=z\) on \(\mathbb A^3\) at the origin and write
\(Q_{N,\nu}=L^{-\nu}T^N/(1-L^{-\nu}T^N)\).
The identity resolution gives \(Q_{1,1}\). Blow up the origin.
The exceptional plane has pair \((1,3)\), and the strict transform
of the surface cuts out a line on it. The two strata over the
origin are therefore \(\mathbb A^2\) and \(\PP^1\). Their
contributions add up to
\begin{equation}\label{simplecancel}
 Q_{1,3}\bigl(L^2+(L-1)(1+L)Q_{1,1}\bigr)
   =Q_{1,3}\,\frac{L^2(1-L^{-3}T)}{1-L^{-1}T}
   =Q_{1,1}.
\end{equation}
The candidate \(-3\) disappears when we put the line back into
the plane. For a singular hypersurface, several surfaces can share
the same curve, and their strata also carry finite cyclic covers.
The main problem in this paper is to make the corresponding
cancellations on all those surfaces at once.

The local Bernstein--Sato polynomial \(b_{f,x}\) is the monic
polynomial of least degree for which
\[
                    b_{f,x}(s)f^s=D(s)f^{s+1}
\]
near \(x\), with \(D(s)\) a polynomial family of holomorphic
differential operators. In \eqref{simplecancel} we have \(b_{z,0}(s)=s+1\).
The Bernstein--Sato form of the monodromy conjecture predicts
that the factors with \(b_{f,x}(-q)\ne0\) can always be removed.
A root at \(-q\) also gives the eigenvalue \(e^{-2\pi i q}\)
on a nearby Milnor fibre \cite{Kash,Mal}.

\subsection{The significance of the order}
At most \(n\) components meet on a log resolution. To see a product
of \(r\) factors of the same ratio in a term of the resolution
formula, one needs \(r\) components of that ratio with a common
intersection. Their intersection has dimension \(n-r\). This
explains the successive changes of geometry in Table~\ref{tab:orders}.

\begin{table}[htbp]
\caption{Intersections that govern the three highest orders.}
\label{tab:orders}
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}l l Y@{}}
\toprule
Order & Intersection & Result\\
\midrule
\(n\) & Point & Nicaise--Xu \cite{NX} show that the only possible
pole of maximal order is the negative log canonical threshold.\\
\addlinespace
\(n-1\) & Curve & Esterov \cite{E} proves the Bernstein--Sato
assertion for principal Rodrigues--Veys poles of order at least
\(n-1\) of the na\"ive motivic zeta function of a polynomial.
The order there is tested at \(T=L^q\) after localization of
the coefficient ring.\\
\addlinespace
\(n-2\) & Surface & Theorem~\ref{main} gives the assertion from
order \(n-2\) onward with the angular coefficient fixed to one
and the cyclic actions retained.\\
\bottomrule
\end{tabularx}
\end{table}

Another way to restrict the candidate poles is to ask which
divisors survive on the log canonical modification of the reduced
hypersurface. Budur--Shi--Zuo \cite[Theorem~1.3]{BSZ} give
Bernstein--Sato roots for these divisors. We use this result in
Section~\ref{opp} to control the surfaces that disappear as we
pass to that model.

\subsection{The simultaneous bound}
An \(m\)-jet \(\gamma\) on \(X\) is a morphism from
\(\operatorname{Spec}\C[t]/(t^{m+1})\) to \(X\).
The condition \(f(\gamma(t))=t^m\bmod t^{m+1}\) prescribes
both the order \(m\) and the first nonzero coefficient, also
called the angular component. Put
\[
 X_{m,1,x}=\{\gamma\in\mathcal L_m(X)\mid\gamma(0)=x,\
                       f(\gamma(t))=t^m\bmod t^{m+1}\},
 \qquad
 Z_{f,x}(T)=\sum_{m\geq1}[X_{m,1,x}]L^{-mn}T^m ,
\]
where \(\mathcal L_m(X)\) is the jet scheme. The group \(\mu_m\)
acts by \(t\mapsto\xi t\). The coefficients lie in
\(R=K_0^{\widehat\mu}(\operatorname{Var}_{\C})[L^{-1}]\),
where \(\widehat\mu=\varprojlim_m\mu_m\). We use good actions
factoring through some \(\mu_m\), so every orbit lies in an
affine open. Besides the scissor relation for invariant closed
subsets we impose the affine-bundle relation
\cite[(2.2.1)]{GLM}. An equivariant affine bundle of rank \(d\)
with affine action has class \(L^d\) times the class of its base.

For \(q>0\), consider all finite presentations
\begin{equation}\label{pres}
 Z_{f,x}(T)=
 \sum_\ell A_\ell(T)\prod_k
         (1-L^{-\nu_{\ell k}}T^{N_{\ell k}})^{-1}
 \quad\text{in }R[\![T]\!],
 \qquad A_\ell(T)\in R[T],\quad \nu_{\ell k},N_{\ell k}\in\Z_{>0}.
\end{equation}
In each summand count the factors of ratio \(q\), with repetitions.
Take the largest of the counts, then minimize it over all
presentations. The resulting integer \(m_q\) is the \emph{order}
at \(-q\). In particular \(m_q=0\) means that some presentation
omits this ratio altogether. This definition makes sense in the
presence of zero divisors. It allows a different presentation
for each \(q\).

\begin{theorem}[High-order motivic monodromy]\label{main}
Let \(b_{f,x}(s)\) be the local Bernstein--Sato polynomial. Then
\[
                 m_q\geq n-2 \quad\Longrightarrow\quad b_{f,x}(-q)=0.
\]
In particular, if \(m_q\ge n-2\), then in every neighbourhood of
\(x\) there are a point \(y\in f^{-1}(0)\), possibly \(y=x\), and a
degree \(j\) such that \(e^{-2\pi i q}\) is a monodromy eigenvalue
on \(H^j(F_y,\C)\), where \(F_y\) is the Milnor fibre of \(f\) at \(y\).
Moreover, there is a \emph{single} presentation \eqref{pres} in which
each ratio \(q\) with \(b_{f,x}(-q)\ne0\) occurs at most \(n-3\) times
in each term.
\end{theorem}

\begin{corollary}[Surfaces in smooth threefolds]\label{threefold}
Let \(f=0\) define a hypersurface in a smooth complex threefold.
At every point \(x\) of the hypersurface, its full local equivariant
motivic zeta function has a denominator presentation \eqref{pres}
in which
\[
                 b_{f,x}(-\nu_{\ell k}/N_{\ell k})=0
                 \quad\text{for every factor}.
\]
In particular the local motivic monodromy conjecture holds in its
Bernstein--Sato form for these hypersurfaces.
\end{corollary}

\begin{corollary}[Specializations]\label{applications}
Suppose that the local topological zeta function has a pole at
\(s=-q\), or that the Hodge--Deligne realization of the local
na\"ive motivic zeta function has a pole at \(T=\zeta(uv)^q\)
for some root of unity \(\zeta\). If its usual order is at least
\(n-2\), then \(b_{f,x}(-q)=0\). In dimension three this holds
for every pole of either specialization.
\end{corollary}

Here the na\"ive zeta function prescribes only the order of
\(f(\gamma)\), allowing any nonzero angular component. The
Hodge--Deligne realization sends \(L\) to \(uv\).
The topological specialization and the convention for its
variable \(s\) are given in Section~\ref{end}.

For \(n=3\) the upper bound \(n-3\) on the unwanted factors
is zero. It matters that one presentation works for all \(q\).
In dimension four the conclusion already includes every pole of
order at least two, leaving the simple poles outside the scope
of the theorem. We impose no reducedness or isolatedness assumption.
The bound concerns whether \(-q\) is a root, without a lower
bound on its multiplicity.

\subsection{How to share a curve among the surfaces}
We argue by contraposition. Fix \(q\) with \(b_{f,x}(-q)\ne0\).
For a component \(E_i\) with data \((N_i,\nu_i)\), define its \emph{defect} by
\[
                 \delta_i=\nu_i-qN_i .
\]
Call a component \emph{balanced} if \(\delta_i=0\), and use the same
word for a component of an intersection of balanced divisors.
A nonzero period of the residue of \(f^{-q}\Omega\), with \(\Omega\)
a local volume form, would give a root at \(-q\). This excludes
balanced points where \(n\) divisors meet. On a balanced curve
the period obstruction and the corner inequality of \cite{E}
leave a rational curve with at most two punctures of defect
different from one.
Here the punctures are the points cut out by the other divisors.
A puncture inherits the defect of its divisor. We call it
\emph{neutral} if this defect is one.

\paragraph{The integer needed at a puncture.}
Let \(C\) be a component of the intersection of \(n-1\) balanced
divisors indexed by \(I\). Omitting \(E_i\) gives a surface \(S_i\)
containing \(C\).
At a neutral puncture cut out by \(E_j\), the integers used to
assign the contribution to these surfaces must satisfy
\[
                         \sum_{i\in I}N_i k_{ij}=N_j .
\]
This is already a restriction on the geometry.
Proposition~\ref{neutralcorner} proves that \(\gcd_{i\in I}N_i\)
divides \(N_j\). With this divisibility one can expand the
cyclic-cover contribution of \(C\) and its punctures and remove
one balanced factor. This brings us from \(n-1\) factors down to
\(n-2\). To remove one more, the choices on each \(S_i\) must
also be compatible with blowups on that surface.

\paragraph{Why one Bernstein equation suffices.}
We take the formal adjoint of the ambient Bernstein equation and
differentiate the resulting identity in \(s\) before taking
residues. The first identity supplies a primitive one-form for the
residue two-form on each surface. The differentiated identity gives
the displayed relation among the residue ratios on all the
surfaces through \(C\). In the case where the ratios are needed,
their integrality is a separate geometric assertion.

\paragraph{Where cancellation takes place.}
We compare the surfaces with ruled models having one or two
distinguished sections. In the difficult case we vary the boundary
in two directions in the relative minimal model program. A quadratic
differential obtained from a double cover then supplies the
half-integral orders needed to construct the ruling. On the ruling
the residue ratios are integral. On an ordinary fibre the
cancellation reduces to one of the identities
\[
 L+z(L)=0,\qquad L-1+z(A)+z(A^{-1})=0,\qquad
                     z(A)=\frac{(L-1)A}{1-A}.
\]
The first accounts for an affine line and its point at infinity,
and the second for a punctured line and its two ends. On a balanced
fibre with one end and one neutral puncture the two corrections
can both be nonzero. Their sum vanishes by \eqref{one-neutral}
because the fibre has self-intersection zero. In each calculation
we identify the cyclic covers in the terms being added, so the
cancellation holds in \(R\).

\subsection*{Organization}
Section~\ref{prelim} treats periods, corners and curves.
Section~\ref{terms} isolates the surface contributions and gives
their transformation under blowup. Section~\ref{prim} relates the
primitives on incident surfaces. Sections~\ref{ruling}--\ref{cover}
construct the rulings. Section~\ref{end} compares the residues,
proves the simultaneous bound and treats the specializations.

\subsection*{AI use.} This article is part of research guided and
curated by N.~Budur. The text and arguments are AI-generated and have
not been verified by a human.  P. Portilla Cuadrado has also obtained an AI-generated proof of a subcase of the main theorem of this paper: each pole of the ordinary local topological zeta function
of a nonzero holomorphic function on a smooth complex threefold yields an eigenvalue
on the Milnor fibre at a nearby point of its zero divisor.

\subsection*{Acknowledgement.}
The project acknowledges support from the grants
KU Leuven Methusalem METH/21/03, FWO G0B3123N, FWO G021127N.

\section{Balanced intersections and the obstruction from periods}\label{prelim}

Fix $q=p/b>0$ in lowest terms and suppose throughout that
$b_{f,x}(-q)\ne0$. In particular $q\ne1$, since $-1$ is always
a root at a zero of $f$. We prove Theorem~\ref{main} by showing
that $n-3$ factors of ratio $q$ per summand suffice. The resolution
formula will first reduce the problem to intersections of dimension
at most two. We then use periods to exclude points and determine
the possible configurations on curves.

\subsection{The resolution formula and equal slopes}
After shrinking $X$, choose an affine open
with an algebraic \'etale coordinate system and coordinate volume
\(\Omega\). There is an algebraic identity
\begin{equation}\label{bern}
                 b_{f,x}(s)f^s=D(s)f^{s+1}
\end{equation}
on this open, with $D(s)$ a polynomial family of algebraic
differential operators. Indeed, fix the order and the degree in $s$
of an operator in an analytic identity at $x$. Place its coefficients
on the left,
divide by \(f^s\), clear powers of \(f\), and equate the coefficients
of \(s\). The resulting finite linear system over \(\mathcal O_{X,x}\)
has a solution in the completion and hence descends by faithful
flatness. Shrink the affine open so the descended identity holds.
The global algebraic Bernstein polynomial on this open divides
$b_{f,x}$. Thus if a birational divisor gives a root
on every such neighbourhood, the same root occurs at $x$. We will
need this observation even for divisors whose centres have positive
dimension.

Take a projective embedded log resolution \(\pi:Y\to X\), isomorphic
off \(f=0\), which also principalizes the ideal of \(x\). Write
\[
 \operatorname{div}(f\circ\pi)=\sum_i N_iE_i,\qquad
 K_{Y/X}=\sum_i(\nu_i-1)E_i,\qquad
 \delta_i=\nu_i-qN_i,\qquad P_i=L^{-\nu_i}T^{N_i}.
\]
Here $K_{Y/X}$ is measured by the pullback of $\Omega$, and the
reduced total transform $\bigcup_iE_i$ has simple normal crossings
(SNC). We call $\delta_i$ the \emph{defect} of $E_i$. A component
of defect zero is \emph{balanced}. A component of defect one is
\emph{neutral}. These are the two distinguished orders of the
multivalued form $f^{-q}\Omega$ on $Y$. At a balanced component
the form has a simple pole, and at a neutral component it has
order zero.

For $J\ne\varnothing$ write $E_J=\bigcap_{i\in J}E_i$,
$E_J^\circ=E_J\setminus\bigcup_{j\notin J}E_j$ and
$g_J=\gcd_{i\in J}N_i$. We call a connected component of $E_J$
\emph{balanced} if every index in its defining set $J$ is balanced.
The indices of $J$ will also be called its active indices.
A \emph{cut} on this component is the intersection with another
$E_j$, taken one irreducible component at a time.

Locally along $E_J^\circ$ write $f\circ\pi=u\prod_{i\in J}z_i^{N_i}$.
The angular cover $\widetilde E_J^\circ$ is defined by
$w^{g_J}=u^{-1}$, with $\mu_{g_J}$ acting by multiplication.
These equations glue by the
changes of the \(z_i\), with powers \(N_i/g_J\).
The Denef--Loeser formula \cite[Theorem~3.3.1]{DL} reads
\begin{equation}\label{dl}
 Z_{f,x}(T)=\sum_{\varnothing\ne J}
 (L-1)^{|J|-1}[\widetilde E_J^\circ|_x]\prod_{j\in J}\frac{P_j}{1-P_j}.
\end{equation}
Here the subscript \(x\) denotes restriction over \(\pi^{-1}(x)\).

For the affine-bundle convention above, one can obtain \eqref{dl}
directly from \cite[Proposition~2.6, (3.2.2) and (3.6.1)]{GLM}.
Take the fibre over \((x,1)\) of the centre and angular maps.
On a stratum trivializing the normal bundles, the angular equation
on the punctured normal lines is \(u\prod_{i\in J} y_i^{N_i}=1\).
Complete the primitive vector \((N_i/g_J)_{i\in J}\) to a basis of
\(\Z^J\). The first monomial \(w=\prod_i y_i^{N_i/g_J}\) gives the
cover above. With contact orders \(k_i\) and \(m=\sum_i k_iN_i\),
rotation by \(\xi\in\mu_m\) sends \(y_i\) to \(\xi^{k_i}y_i\)
and \(w\) to \(\xi^{m/g_J}w\). This is the standard projection to
\(\mu_{g_J}\), also for the diagonal action with all \(k_i=1\).
Each remaining monomial is a punctured line with a character.
The affine-bundle and scissor relations give the factor
\((L-1)^{|J|-1}\), and summing over the strata gives \eqref{dl}.

In particular the presentations defining \(m_q\) exist. Write
\(Z=Z_{f,x}(T)\) and \(r=n-2\). A term of \eqref{dl} with at least
$r$ factors of ratio $q$ lies on a balanced intersection meeting the
fibre over $x$ and of dimension at most $n-r=2$. We consider only
such intersections in the sequel.

\subsection{The period obstruction}
A nonzero period of the residue of $f^{-q}\Omega$ on a balanced
intersection would force $-q$ to be a Bernstein root. To see why,
we transpose the derivatives in \eqref{bern} inside an integral.
We record the product rule here because the same calculation, with
$s$ still variable, will later determine the contributions of all
the surfaces through a given curve.

For holomorphic functions $A,B$ and a coordinate vector field
$\partial_i$ dual to the coordinates defining $\Omega$, we use
\[
 A\,\partial_iB\,\Omega
    =\dd(AB\,\iota_{\partial_i}\Omega)
      -(\partial_iA)B\,\Omega .
\]
Iteration transposes each derivative, with the error terms a sum
of exact differentials. If \(A\) also includes a smooth cutoff in
parameters \(z,\bar z\), wedging with all the \(\dd\bar z\)
annihilates the antiholomorphic derivatives in this rule. The
ordinary transpose may then differentiate the cutoff but never
requires it to be holomorphic.

We must allow a balanced intersection $S$ to move over a
positive-dimensional image. We take transverse slices to construct
cycles, but integrate the identity \eqref{bern} on $X$ itself.
This avoids any assumption on the behaviour of Bernstein polynomials
under slicing.

Near a general point of $\pi(S)$ choose algebraic \'etale
coordinates $(z,y)$ on $X$ such that the $d$ differentials of
$z$ are independent on the image, of dimension $d$. We can
take linear combinations of the original coordinates.
Use a small polydisk in $z$ and write $x(z)$ for the local branch
of the image. When $d=0$ this is the fixed point $x$. When $d>0$
choose the branch arbitrarily near $x$.
Generic smoothness for the projection on every
resolution stratum over the image, and properness, give simultaneous
SNC resolutions on $z=\mathrm{constant}$ near these fibres, with
unchanged numerical data by adjunction. More explicitly, restrict
each stratum to the inverse image of the smooth image locus and
use a smooth stratification of this restriction. The strata not
dominating the image can be avoided. For each of the others
surjectivity on the tangent spaces implies surjectivity on the
tangent spaces of the ambient SNC strata containing it.
The closed intersections over the image have smooth proper general
fibres with the remaining cuts relatively SNC.

For the period test it suffices to have these SNC charts near the
compact cycles used below. In particular it applies on an SNC open
of a later birational model, without principalizing the ideal of $x$
there.

Let $G$ be a connected component of the intersection in a
general slice, lying over its centre $x(z)$. We denote by $G^\circ$
the complement in $G$ of all the remaining cuts. For the active
set $J$ put
\[
   g_J=\gcd(N_i:i\in J),\quad N=g_J,\quad \nu=qg_J,\quad
   M=\bigotimes_{i\in J}(\OO(E_i)|_G)^{N_i/g_J}.
\]
The integers $qN_i=\nu_i$ for $i\in J$ ensure that $b\mid g_J$.
Write $\Omega=\dd z\wedge\Omega_{\rm slice}$, with $\dd z$ the
product of the parameter differentials. In normal coordinates $y_i'$
the two leading coefficients $u,v$ are units on $G^\circ$,
obtained by restriction from the slice equations
\[
 f\circ\pi=u\prod_{i\in J}(y_i')^{N_i},\qquad
 \pi^*\Omega_{\rm slice}=v\prod_{i\in J}(y_i')^{\nu_i}
                  \bigwedge_{i\in J}\dlog y_i'\wedge\dd w ,
\]
where $\dd w$ is a coordinate volume along $G$. The factors of
$M$ record changes of normal coordinates. Taking logarithmic
residues in all active coordinates in a fixed order gives
$v u^{-q}\dd w$. This form becomes single-valued on the cyclic
cover $a^{g_J}=u^{-1}$, where it is $v a^{qg_J}\dd w$. It already
descends to the cover
\[
             \lambda^b=u^{-1},\qquad \lambda=a^{g_J/b},
\]
on which it equals $v\lambda^p\dd w$. The coordinate changes
for these covers are those in \eqref{dl}. In particular the
residue is intrinsic up to the sign of the ordering.

We call the ordinary cohomology class of this form on the
$b$-cover of $G^\circ$ the \emph{root class}. Equivalently, one can
work on a connected component, since the deck group permutes the
components transitively and acts on the form by a character.
We use this convention also for a root of a rational pluriform on
a surface.

\begin{lemma}\label{periods}
If the root class on such a $G$ is nonzero, then $b_{f,x}(-q)=0$.
\end{lemma}
\begin{proof}
Suppose $b_{f,x}(-q)\ne0$. Write $\dd\bar z$ for the product
of the conjugate parameter differentials. For a smooth cutoff
$\varphi(z,\bar z)$ supported in the parameter disk, transpose
$D(-q)/b_{f,x}(-q)$ in \eqref{bern} by the product rule above.
On each branch off $f=0$ this gives
\begin{equation}\label{cutoff}
 f^{-q}(\varphi-fH_\varphi)\Omega\wedge\dd\bar z
      =\dd(f^{-q}\xi_\varphi\wedge\dd\bar z).
\end{equation}
Here $H_\varphi$ is the transpose applied to $\varphi$, hence
bounded on compact sets. The form $\xi_\varphi$ is single-valued
since each $f^q\partial^\beta f^{1-q}$ is single-valued. Both
$H_\varphi$ and $\xi_\varphi$ are supported over
$\operatorname{supp}\varphi$.

Put $h=|J|$. Transport a compact piecewise smooth real
$(n-d-h)$-cycle of nonzero period on the $b$-cover of $G^\circ$
over a smaller closed parameter disk. This uses a smooth local
trivialization of the family of pairs near the cycle and lifting
to the finite cover. Its period $c(z)$ varies continuously. We
may choose $\varphi$ supported in the interior with
$\int\varphi c\,\dd z\wedge\dd\bar z\ne0$.

Over this family take the product of the $h$ oriented normal
circles of radius $\epsilon$ in Hermitian metrics. For a relative
tubular chart take a smooth retraction preserving $z$ and identify
the bundles $\OO(E_i)$ smoothly with the pullbacks of their
restrictions, by the identity along the stratum. Their canonical
sections give normal coordinates by transversality. In local
frames the quotient of $f\circ\pi$ by its leading monomial
$u\prod_i(y_i')^{N_i}$ is $1+O(\epsilon)$ on the circles. The root
$\lambda$ on the cover, the integral powers $(y_i')^{-N_i/b}$
and the inverse $b$th root of this quotient near one give a
branch of $f^{-1/b}$. These branches agree since their leading
terms agree under the changes of frame.

The resulting real $(n+d)$-chain has boundary off the cutoff
support. Pulling back \eqref{cutoff} to this chain and applying
Stokes' theorem shows that the integral vanishes.
After rescaling the circles, the smooth coefficients converge
with their tangential derivatives, uniformly on the finitely many
compact pieces of the cycle. Each $\dlog y_i'$ has vertical limit
$i\,\dd\theta_i$, and only the product of all these vertical parts
contributes in the limit. The term containing $fH_\varphi$ is
$O(\epsilon^{\sum_{i\in J} N_i})$ by balance. The other term tends to
\[
           \pm(2\pi i)^h\int \varphi(z)c(z)\,\dd z\wedge\dd\bar z
            \ne0,
\]
a contradiction. When $d=0$ take $\varphi=1$ and omit the
parameter integration.
\end{proof}

\subsection{Divisibility at a neutral corner}
When a further component meets a balanced curve at a point, the
angular cover over that point can be smaller than the cover over
the curve. We need to know that the degree stays unchanged whenever
the new component is neutral. The key is an equality case of
Esterov's corner inequality. We first explain how adjunction
controls the local Cartier indices that occur in this case.

We use the standard facts on divisorial log terminal (dlt) pairs
in \cite{K,KM}. For such a pair the log canonical (lc) centres are
normal, their intersections are unions of lc centres, and the pair
is SNC at their generic points.
For an lc curve $W$, write
\[
 (K_Y+\Delta)|_W=K_W+\Theta
\]
for iterated adjunction along the components cutting out $W$.
The \emph{different} $\Theta$ is the effective boundary obtained
by this residue construction. We need its coefficients point by
point, so throughout we use the actual divisor.

\begin{lemma}\label{index}
Let $(Y,\Delta)$ be a complex dlt $\Q$-pair and let $W$ be the
minimal lc centre through a closed point $y$. Suppose $\dim W=1$
and put $\theta=\operatorname{coeff}_y\Theta$. If an integral
$\Q$-Cartier Weil divisor has local Cartier index $m$ at $y$, then
\[
                         m(1-\theta)\le1.
\]
If $\theta=1-1/r$ with $r$ a positive integer and one such index
is divisible by $r$, then every such index divides $r$.
\end{lemma}

\begin{proof}
A local index $m$ gives a cyclic cover of degree $m$. We show
that over $W$ the induced cover of the curve is totally
ramified at $y$. For a divisor $A$ of index $m$ take the local
cyclic index cover $h:Y'\to Y$ defined by a trivialization of $mA$.
The algebra
$\bigoplus_{j=0}^{m-1}\OO_Y(jA)$ is reflexive and the cover is
\'etale in codimension one, hence normal by Serre's criterion.
There is a unique point $y'$ above $y$. Indeed each homogeneous
element of nonzero degree is nilpotent in the special fibre.
Otherwise its $m$-th power is a unit, so the element trivializes
$jA$ at $y$, contrary to $0<j<m$.
The nonzero-degree parts therefore generate a nilpotent ideal
in the special fibre algebra, with quotient the residue field at $y$.

The crepant pair $(Y',h^*\Delta)$ is dlt. Log discrepancies
multiply by ramification indices \cite[Proposition~5.20]{KM}.
Every lc centre upstairs thus maps onto an lc centre downstairs.
The cover is \'etale over the SNC locus by purity, and this locus
contains the generic point of each lc centre. This gives the dlt
criterion upstairs. The closures of the lifts of the generic
point of $W$ are lc curves through $y'$. Two distinct lifts would
intersect in a zero-dimensional lc centre, whose image would
contradict minimality of $W$. Consequently $W'\to W$ is a
single degree-$m$ map of smooth curves, totally ramified at $y$.

Take a generator of a sufficiently divisible Cartier multiple
of $K_Y+\Delta$ near $y$. Its pullback is a generator upstairs.
The iterated residues, in the same order of components, commute
with pullback at the generic point of $W'$ by \'etaleness.
Thus they agree as rational pluriforms after pullback to $W'$.
The ramification formula on curves gives
\[
              0\le\theta'=m\theta-(m-1).
\]
For the last assertion an index divisible by $r$ is now equal
to $r$. The finite subgroup of the local class group generated
by this class and any other torsion class contains an element
of order the least common multiple of their orders. Apply the
bound to this element.
\end{proof}

\begin{proposition}\label{neutralcorner}
Suppose $n$ components meet at a point $p$ and $n-1$ of them,
indexed by $I$, are balanced. The remaining component $E$
satisfies $\delta_E\le1$. In case of equality,
\begin{equation}\label{gcd}
                     \gcd(N_i:i\in I)\mid N_E .
\end{equation}
\end{proposition}

\begin{proof}
The inequality is due to Esterov \cite[Proposition~5.1]{E}.
We recall the contraction argument of \cite[Lemmas~5.2, 5.4, 5.5
and (66)--(68)]{E} and use Lemma~\ref{index} to treat equality.
We may suppose $\delta_E>0$ and $E$ exceptional, since a strict
transform has defect $1-qN_E<1$.

\emph{Finding the curve.}
Let $\Delta$ have coefficient one on exceptional components and
$\min(1,qN_i)$ on strict transforms. Run a relative $K+\Delta$
minimal model program with scaling over $X$, as in
\cite[proof of Theorem~2.4]{NX}. Indeed, subtracting a sufficiently
small positive multiple of $\divi f$ gives a Kawamata log terminal
(klt) boundary without changing the relative class. Since the map
is birational this boundary is relatively big. Choose an effective
ample scaling divisor so that the perturbed pair remains klt and
its log canonical class becomes relatively nef after adding the
divisor \cite[Corollary~1.4.2]{BCHM}. The models remain
$\Q$-factorial and dlt for the original boundary \cite[3.44]{KM}.
On each model let $K$ be the divisor of the volume. On the final
one $K+\Delta-q\divi f$ is relatively nef with nonpositive
pushforward to $X$, so is nonpositive by the negativity lemma
\cite[3.39]{KM}. As its coefficient along $E$ would be $\delta_E>0$,
$E$ must disappear.

Let $g$ be the first extremal contraction changing a neighbourhood
of $p$, taking the contracting side for a flip. The SNC chart at
$p$ is still unchanged on the source. Since $g_*\OO=\OO$ and
$-(K+\Delta)$ is $g$-ample, $p$ is the unique minimal lc centre
meeting $g^{-1}(g(p))$ by \cite[Proposition~25]{dFKX}. Hence
every floor component meeting this fibre passes through $p$.
The fractional strict terms cancel against $q\divi f$, so on
the contracted ray $R$ we have
\[
                0>(K+\Delta)\cdot R=\delta_E E\cdot R.
\]
A contracted curve through $p$ lies in $E$ and cannot lie in all
$n$ components. Some balanced component $D_0$ thus has positive
degree on $R$.

The lc curve $W$ through $p$ cut out by the other $n-1$ components
lies in the exceptional locus of $g$ by the pairing in
\cite[proof of Theorem~19, Case~1]{dFKX}. In fact $g(W)=g(p)$.
Otherwise $W$ is a minimal lc centre meeting a general fibre
over $g(W)$, since no proper subcentre dominates $g(W)$. The
positive degree of $D_0$ forces it to meet that fibre, so uniqueness
would give $W\subset D_0$, contrary to transversality at $p$.
Thus $W$ is complete and meets $D_0$ only at $p$, since another
meeting would give a second point centre in $g^{-1}(g(p))$.

\emph{Using equality in adjunction.}
Write $\theta_y$ for the coefficient of the different on $W$ at
$y$. We have $\theta_p=1$ and $(K+\Delta)\cdot W<0$, whence
$W\simeq\PP^1$ and $\sum_{y\ne p}\theta_y<1$. At each $y\ne p$
the minimal lc centre is $W$. If $m_y$ is the local Cartier index
of $E$ there, Lemma~\ref{index} gives $\theta_y\ge1-1/m_y$.
At most one $m_y$ exceeds one. Let $m$ be this index, or one if
there is none. Then $mE$ is Cartier along $W$, including at $p$,
and $-m E\cdot W$ is a positive integer. Thus
\[
  0<-\delta_E E\cdot W=1-\sum_{y\ne p}\theta_y
                         \le 1/m \le -E\cdot W .
\]
This proves $\delta_E\le1$.

Equality forces $-m E\cdot W=1$ and $\theta_y=1-1/m_y$ off $p$.
Apply Lemma~\ref{index} also to the dlt pair with boundary
$\lfloor\Delta\rfloor$. Its different still has coefficients at
least $1-1/m_y$ off $p$. The difference of the two differents is
the effective restriction of the fractional part of $\Delta$,
by $\Q$-factoriality and adjunction. This restriction is therefore
zero off $p$, and at $p$ all branches are already accounted for.
Thus no fractional component meets $W$.

By the last assertion of Lemma~\ref{index}, $mE_i$ is Cartier along
$W$ for every $i\in I$. Intersecting the principal divisor of $f$
with $mW$ gives
\[
                    N_E=\sum_{i\in I} N_i\,m(E_i\cdot W).
\]
All coefficients on the right are integral, proving \eqref{gcd}.
\end{proof}

\subsection{The remaining curves}
We now combine the two restrictions. There is no $n$-fold balanced
point over $x$, since its residue
on the cover of a point gives a nonzero period. More generally, an
intersection of dimension one or two generically finite over an image
of the same dimension is excluded by the transverse version of
Lemma~\ref{periods}. It follows that every \((n-1)\)-fold balanced
curve \(C\) meeting the fibre maps to \(x\), and every \((n-2)\)-fold
balanced surface \(S\) maps to \(x\) or to a curve.

Consider a balanced curve $C$ or, with the same notation, a
connected general transverse fibre of a balanced surface over a
curve. The cuts on $C$ are its \emph{punctures}. A puncture cut
out by $E_j$ has defect $\delta_j$ and is called an \emph{end}
when $\delta_j\ne1$. In the transverse case we apply
Proposition~\ref{neutralcorner} to the induced projective
resolution on a general algebraic slice. This argument uses
only the numerical data, which are unchanged by adjunction.
A balanced puncture would give a point with nonzero root class
on the slice, excluded by Lemma~\ref{periods} applied to the
ambient equation. Thus in either case $\delta_j\ne0$ and
$\delta_j\le1$. Adjunction gives
\[
                        \sum_j(1-\delta_j)=2-2g(C).
\]
Indeed the $b$th power of the residue is a rational $b$-canonical
form whose order at each puncture is $b(\delta_j-1)$. Since each
summand on the left is nonnegative, the genus is at most one.
In genus one every puncture is neutral, so the root form extends
to a nonzero holomorphic form on the compactified root cover and
has a nonzero period. This contradicts Lemma~\ref{periods}.

In genus zero suppose $k\ge3$ ends remain. We give the period
argument directly, following \cite[Lemma~4.7 and Theorem~4.8]{E}.
Each end satisfies $-1<\delta_j<1$ by adjunction and
$\delta_j\ne0$. On a connected component of the root cover all
periods vanish by Lemma~\ref{periods}. Integration gives a
primitive, meromorphic across the punctures since small-circle
periods vanish. By averaging over the deck group of this component,
project the primitive to the character of the form. At a point
over an end with ramification index $e_j$, the root form has order
$e_j\delta_j-1$. The primitive has order $e_j\delta_j$, since
$\delta_j$ is nonintegral and inertia therefore acts on the form
by a nontrivial character, excluding an additive constant. If the
component has degree $D$, the sum of the orders of the primitive
over the ends is $D\sum_{\rm ends}\delta_j=D(k-2)>0$.
The primitive has no poles elsewhere,
contradicting degree zero of a principal divisor.

Thus $C$ is rational and adjunction leaves exactly two
possibilities for its ends,
\[
 \begin{array}{c|c}
    \text{number of ends}&\text{defects at the ends}\\ \hline
    1 & -1\\
    2 & \alpha,-\alpha\quad (0<\alpha<1).
 \end{array}
\]
We call these curves \emph{one-ended} and \emph{two-ended},
respectively. Both can have additional neutral punctures.
At each such puncture the gcd of the active multiplicities
divides the puncture multiplicity by Proposition~\ref{neutralcorner}.

\section{Distributing the curve contributions among the surfaces}\label{terms}

A balanced surface has $r=n-2$ defining components. Its ordinary
strata already have the desired number $r$ of balanced factors
for the calculation of the leading term. A balanced curve, however,
has $r+1$ defining components and belongs to $r+1$ such surfaces.
We will cancel one of its factors in each summand and assign the
summand to the surface defined by the other $r$ components. This
assignment requires a choice at each neutral puncture. The choice
must work on all incident surfaces at once.

\subsection{The data on a surface}
Fix a balanced surface $S$ with active set $J$. Put
$N=\gcd_{i\in J}N_i$ and $\nu=qN$. The leading coefficients of
$f$ and of the logarithmic volume in the normal variables, as in
Section~\ref{prelim}, define rational sections $F$ of $M^{-N}$
and $\Phi$ of $\omega_S\otimes M^{-\nu}$, respectively. Set
\[
 M=\bigotimes_{i\in J}\OO(E_i)|_S^{\,N_i/N},\qquad
 \Psi=\Phi^b/F^p,\qquad \rho=\Psi^{1/b}.
\]
Here $\Phi^b$ denotes a tensor power. Because $b\nu=pN$,
$\Psi$ is a rational $b$-canonical form on $S$, and $\rho$
is the residue form on its root cover. On a cut by $E_j$ the
orders of $F,\Phi$ are $N_j,\nu_j-1$, respectively, so
$\ord\Psi/b=\delta_j-1$ there.

We will compare $S$ with other smooth models of its function field.
For a curve $C$ on any such model define the \emph{label}
\[
 \ell_C=(\ord_CF,1+\ord_C\Phi)\quad\text{in}\quad
 \Lambda=\Z^2/\Z(N,\nu),\qquad e=(0,1).
\]
The two orders are taken in compatible rational frames for $M$
and an ordinary canonical frame at the generic point of $C$.
The quotient removes the ambiguity from the choice of frame for
$M$. The defect of a label $(a,c)$ is $c-qa$, well defined in
$\Lambda$. We call a curve of defect zero a \emph{balanced curve}
also on these models. An unmarked curve on the initial surface
has label $e$.

The monomial $P_C=L^{-c}T^a$ attached to a label is independent
of its representative once we impose $L^{-\nu}T^N=1$. Accordingly
we compute the surface contribution in the following quotient of a
localization of $R[T]$,
\[
 R\big[T,T^{-1},(1-(L^{-1}T)^j)^{-1}\mid j>0\big]
       \big/\big(1-L^{-\nu}T^N\big).
\]
The extra denominators have slope one, which is allowed because
$b_{f,x}(-1)=0$. In the quotient, $(L^{-1}T)^N=L^{\nu-N}$ with
$\nu\ne N$. Thus $1-L^l$ is a unit for $l\in\Z\setminus\{0\}$,
since it divides the unit $1-L^{|l|(\nu-N)}$. For a label
represented by $(a,c)$ we have $P_C^N=L^{a\nu-cN}$. Hence
$1-P_C$ is a unit whenever the defect is nonzero. We justify
the reduction modulo $1-L^{-\nu}T^N$ at the end of the next
subsection.

\subsection{The surface formula}
Let $C$ be a balanced curve with active set $I$ and put
$g=\gcd_{i\in I}N_i$. For each $i\in I$ let $S_i$ be the
component of $E_{I\setminus\{i\}}$ containing $C$. At a neutral
puncture cut out by $E_j$, Proposition~\ref{neutralcorner} gives
$g\mid N_j$. We may therefore choose integers $k_{ij}$ satisfying
the compatibility relation
\begin{equation}\label{compat}
                   \sum_{i\in I}N_i k_{ij}=N_j .
\end{equation}
In sums over punctures we count each point separately, even
if the cutting divisor is the same. Put
\[
             d_i=-C^2_{S_i},\qquad c_i=d_i-\sum_j k_{ij},
\]
where the sum runs over the neutral punctures. On $S_i$ write $Q=P_i$
and $[k]_Q=(1-Q^k)/(1-Q)$. This is an integral Laurent polynomial
for every $k\in\Z$, so evaluation is meaningful even at $Q=1$.
Write $a_1$ for the single end, or $a_1,a_2$ for the two ends,
in which case put $h=\gcd(g,N_{a_1})$. We assign to $S_i$
the following correction from $C$,
\begin{align}\label{reg}
 R_{C,i}&=-(L-1)\muh g\sum_j
               \frac{Q[k_{ij}]_Q}{1-P_j}\\
 &\quad+
 \begin{cases}
 (L-1)\muh g\,LQ[c_i]_Q/(1-P_{a_1})&\text{one end},\\
 (L-1)^2\muh h\,Q[c_i]_Q/
         ((1-P_{a_1})(1-P_{a_2}))&\text{two ends}.
 \end{cases}\notag
\end{align}
Here $\mu_g$ carries the regular action. To form the
\emph{surface contribution} $A_x(S)$ add the corrections for all
balanced curves on $S$ meeting the fibre over $x$ to the ordinary
terms from strata avoiding the balanced cuts. For an exact stratum
on $S$ with additional indices $K$ these terms are
\[
         [\widetilde S_K^\circ|_x]\prod_{j\in K}z(P_j),
    \qquad z(A)=\frac{(L-1)A}{1-A}.
\]
The cover has equation $w^{g_K}=u^{-1}$ for $g_K=\gcd(N,N_j:j\in K)$,
where $u$ is the unit of $F$ after removing the indicated orders.
It retains the multiplication action on $w$.

For $d\ge0$ let $\mathcal F_d$ be the additive span in
$R(\!(T)\!)$ of expressions \eqref{pres} with Laurent polynomial
numerators and at most $d$ factors of ratio $q$ per term. The
congruence we seek is
\begin{equation}\label{sum}
 Z\equiv\sum_{J,S} H_J A_x(S)\pmod{\mathcal F_{r-1}},
 \qquad H_J=(L-1)^{|J|-1}\prod_{i\in J}\frac{P_i}{1-P_i}.
\end{equation}
Here $S$ ranges over the components of $E_J$ with $|J|=r$
and all indices of $J$ balanced. A representative of $A_x(S)$
is used before multiplication by $H_J$. In particular, vanishing
of each $A_x(S)$ will imply $Z\in\mathcal F_{r-1}$.

\emph{The covers on a curve.}
Only the curves require a calculation. The sum of the terms of
\eqref{dl} with balanced indices exactly $I$ supported on $C$,
after removing $H_I$, is
\[
              [\widetilde C^\circ]
                 +\sum_j[\mu_{\gcd(g,N_j)}]z(P_j).
\]
Here the sum includes the ends. In rational normal frames the
inverse leading coefficient has orders $-N_j$ modulo $g$ at the
punctures. Since $g\mid N_j$ at a neutral puncture, the cover
extends there with fibre the regular class $[\mu_g]$. Filling
all such punctures leaves the following two possibilities.

With one end, the remaining cover is the product of the affine
line with \(\mu_g\). Indeed the sum of the puncture orders is a
multiple of \(g\), by restricting the principal divisor of \(f\)
to \(C\), so the remaining order is a multiple of \(g\).
On \(\PP^1\) the cover is then trivial.
In the two-end case the cover is \(w^g=t^{-N_{a_1}}\) on the
punctured line. The primitive monomial
\(w^{g/h}t^{N_{a_1}/h}\) has values in \(\mu_h\), and a
complementary monomial gives a punctured line with diagonal action.
The equivariant affine-bundle relation gives the class
$(L-1)[\mu_h]$. The two endpoint classes have the same order
$h$ by the degree relation. In particular these identities hold
with the cyclic actions retained.

\emph{Cancelling a balanced factor.}
After filling the neutral punctures we must subtract the added
fibres. Combining each subtraction with its puncture term gives
\[
     [\mu_g](z(P_j)-1)=[\mu_g]\frac{LP_j-1}{1-P_j}.
\]
The open curve with its ends contributes, after the same
factorization by $H_I$,
\[
\begin{cases}
 [\mu_g](L-P_{a_1})/(1-P_{a_1}) &\text{one end},\\
 (L-1)[\mu_h](1-P_{a_1}P_{a_2})/
     ((1-P_{a_1})(1-P_{a_2})) &\text{two ends}.
\end{cases}
\]
By \eqref{compat}, $LP_j=\prod_{i\in I}P_i^{k_{ij}}$.
Since the normal bundle of $C$ in $S_i$ is $\OO(E_i)|_C$,
the degree of the principal divisor of $f$ on $C$ gives
$\sum_{i\in I}N_i d_i=\sum_{\text{all punctures }j}N_j$.
Using the defects of the ends we obtain $P_{a_1}=L\prod_i P_i^{c_i}$
or $P_{a_1}P_{a_2}=\prod_i P_i^{c_i}$, respectively.

Each numerator is thus a scalar multiple of $1-\prod_i P_i^{v_i}$.
For any ordering of $I$ the telescoping identity is
\[
  1-\prod_iP_i^{v_i}
     =\sum_i\left(\prod_{k<i}P_k^{v_k}\right)(1-P_i)[v_i]_{P_i}.
\]
After multiplication by $H_I$ we may replace the product over
$k<i$ by one modulo $\mathcal F_{r-1}$, since its difference
from one cancels a second balanced factor. Finally
$H_I(1-P_i)=(L-1)P_iH_{I\setminus\{i\}}$. This proves \eqref{reg}
and hence \eqref{sum} for the displayed representatives.

\emph{Independence of representatives.}
Let $A$ be the localization of $R[T^{\pm1}]$ at the slope-one
binomials $1-(L^{-1}T)^j$, $j>0$, and let $B$ also invert the
finitely many denominators of ratio different from $q$ occurring
in the chosen representatives. Put $P=L^{-\nu}T^N$. Since these
additional denominators are units modulo $1-P$, the natural map
$A/(1-P)\to B/(1-P)$ is an isomorphism. In $B$ we have
\[
             (1-P_i:i\in J)=(1-P).
\]
Indeed $P_i=P^{N_i/N}$, the exponents have gcd one, and
$(1-P^a)-P^{a-b}(1-P^b)=1-P^{a-b}$ for $a\ge b$.
Thus multiplying a difference of representatives by $H_J$
cancels at least one active factor in each term. This changes
\eqref{sum} only by an element of $\mathcal F_{r-1}$. All the
inverted binomials are units in $R(\!(T)\!)$, and the calculation
requires no cancellation of a scalar in $R$.

\subsection{Comparison under point blowups}\label{moves}
The advantage of \eqref{sum} is that each surface can now be
studied on a convenient birational model, provided the integers
in \eqref{reg} are transported correctly. We derive the local
rules and check that they preserve the contribution over the
centre of each blowup.

\emph{Labels and covers.}
At a corner the exceptional label is the sum of the two incident
labels. A blowup at a smooth boundary point adds $e$ to the incident
label, and an interior blowup has exceptional label \(2e\).
These follow by pulling back \(F,\Phi\), with the ordinary
Jacobian in \(\Phi\). Replacing a normal frame or extending the
line differently over a boundary modification changes the labels
by multiples of \((N,\nu)\). The remaining unit changes by an
\(N\)-th power, and the angular root coordinate changes by the
corresponding power \(N/g_K\). Thus the cyclic covers identify
equivariantly. Write $D$ for the reduced divisor of marked curves
on a smooth surface model. A mark records a curve in the
stratification, possibly an ordinary curve of label $e$.
We keep all curves of label different from $e$ marked. On any
such model let $a_B$ be the first coordinate of a representative of
the label of a marked curve $B$. For a balanced curve $C$ use
$g=\gcd(N,a_C)$ and, in the two-ended case, $h=\gcd(g,a_B)$ for
a curve $B$ cutting out an end. These gcds are independent of
the representatives.

Adjunction on a complete boundary curve $C\simeq\PP^1$ with $s$
incidences gives the degree relation
\begin{equation}\label{surface-degree}
             C^2\ell_C+\sum_{j\text{ incident}}\ell_j=(s-2)e.
\end{equation}
More generally the two degree identities for \(F,\Phi\) give
\(\sum_j\ell_j D_j=e(K_S+D)\) upon intersection with any
complete test curve.

\emph{Why one end is easier than two.}
Write $Q=P_C$ for a balanced curve $C$ and $d=-C^2$.
For a neutral neighbour $j$ we call an integer $k_j$ with
$\ell_j=e+k_j\ell_C$ a \emph{lift} of its label. On the original
$S_i$ we have such a lift by reducing \eqref{compat} modulo
$(N,\nu)$, since the labels for $I\setminus\{i\}$ are trivial.
On other models we assume this congruence in the following
calculations and verify it in Section~\ref{end}.
For a one-ended curve \eqref{surface-degree}
then forces the end label to be $-e+k_-\ell_C$ with
$k_-+\sum_j k_j=d$ modulo the order of $\ell_C$. We can choose
the lifts with this equality in $\Z$.

For a one-ended curve the value of \eqref{reg} is independent of
these choices. Indeed, the kernel of the defect map on
$\Lambda$ is the finite group generated by $(b,p)$ modulo
$(N,\nu)$. Let $t$ be the order of $\ell_C$ in this kernel. A change preserving the sum changes each geometric
sum by an integral multiple of $[t]_Q$, and the multiples add to
zero. In a product with $[t]_Q$ one has $Q=1$, since $Q^t=1$.
The two coefficients $L/(1-L)$ and $-1/(1-L^{-1})$ then
coincide. Thus the changes cancel without dividing by $t$.

Suppose there is one end and just one neutral neighbour $j$.
Write $P_j=Q^k/L$ and $P_-=LQ^{k_-}$ with $k+k_-=d$.
By $[a+b]_Q=[a]_Q+Q^a[b]_Q$ we have
\[
 -[k]_Q(1-LQ^{k_-})+L[k_-]_Q(1-Q^k/L)=(L-1)[d]_Q .
\]
Thus the \emph{sum} of the two terms in \eqref{reg} is
\begin{equation}\label{one-neutral}
              \frac{(L-1)^2[\mu_g]\,Q[d]_Q}{(1-P_-)(1-P_j)} .
\end{equation}
In particular it vanishes when $d=0$, even if the neutral label
does not admit the lift zero. For instance, if $(N,\nu)=(2,4)$
and $\ell_C$ is the class of $(1,2)$, then $\ell_C$ has order
two. The neutral label $e+\ell_C$ admits exactly the odd lifts.

\emph{Blowups away from balanced curves.}
For a smooth point of a boundary component of monomial $A$,
or an intersection of two components of monomials $A,B$, the
identities with the common cover suppressed are
\[
 z(A)=z(A/L)(L+z(A)),\qquad
 z(A)z(B)=z(AB)(L-1+z(A)+z(B)).
\]
They apply at a smooth boundary point or at a corner when the
exceptional defect is nonzero. The common covers are the root
sets of orders $\gcd(N,N_A)$ and $\gcd(N,N_A,N_B)$, where
$N_A,N_B$ denote the exponents of $T$. The factors of $L-1$
come from the primitive monomial calculation above. For an
interior point use $(L+1)z(L^{-2})=1$.

If a smooth blowup creates a balanced curve, the old monomial
on the boundary is $LQ$. The one-ended formula with $k_-=1$
gives the former term $[\mu_g]z(LQ)$. If a corner blowup creates
a balanced curve, then $d=1$ and $Q=AB$. The formula for two
neighbours gives $[\mu_{\gcd(N,N_A,N_B)}]z(A)z(B)$, including
the case of one end and one neutral neighbour by \eqref{one-neutral}.
These verifications apply to the curve types listed in Section~\ref{prelim}.

\emph{Blowups at an end.}
At the intersection of a balanced curve $C$ with an end of
monomial $A$, the exceptional monomial is $QA$ and $d$ increases
by one. In the two-ended case $c_i$ in \eqref{reg} becomes $c_i+1$,
and
\[
 [c_i]_Q(1-QA)-[c_i+1]_Q(1-A)=A-Q^{c_i}.
\]
Here \(Q^{c_i}\) is the product of the two end monomials by
\eqref{surface-degree}. Thus the old end term minus the new
one is exactly the new ordinary contribution
\([\mu_h]z(QA)(L-1+z(A))\). The neutral terms are unchanged.
For a one-ended curve increase the lift at the point by one.
In the one-ended case the same calculation also applies to a
neutral neighbour. For $A=LQ^k$ or $A=Q^k/L$, multiplication
of $A-Q^k$ by $L$ or $-1$, respectively, gives the ordinary
contribution with its cover of degree $g$.

\emph{Blowups at neutral or unmarked points.}
For a two-ended curve the individual lifts matter. We use the
following three rules in comparing the expressions \eqref{reg}.
\begin{itemize}
\item A blowup on $C$ away from the other marks adds a neutral
incidence with lift $1$.
\item A blowup at a neutral corner replaces its lift $k$ by $k+1$.
\item A transverse ordinary mark of label $e$ added at a point of
$C$ away from the other marks is assigned lift $0$.
\end{itemize}
These are choices of lifts for the surface calculation. To realize
them by residues we will need the hypotheses of Lemma~\ref{corner}.
In particular the label $e$ alone does not justify forgetting a
mark with its assigned lift.

In the first two cases $c_i$ stays fixed. At a smooth blowup
the new open affine-line contribution with constant \(g\)-cover
cancels the extra neutral term
$-(L-1)[\mu_g]Q/(1-Q/L)$. This also checks the smooth
blowup on a one-ended curve, with the choice $k=1$ for the new mark.
At a neutral corner put $A=Q^k/L$. Then
\[
 (L-1)Q\left(\frac{[k+1]_Q}{1-QA}-\frac{[k]_Q}{1-A}\right)
   =\frac{(L-1)^2QA}{(1-A)(1-QA)}.
\]
The exceptional open has class \((L-1)[\mu_g]\) before its
weight and the endpoint on the old neighbour has regular
$g$-cover. Indeed, the congruence of the exponents reduces the
open cover to its primitive torus component of order $g$. This
gives exactly
the correction displayed above, multiplied by \([\mu_g]\).
An added ordinary mark contributes \(z(L^{-1})=1\) away from
balanced curves and does not change any cover. At $C$ its
correction with lift zero vanishes.

The inverse operations preserve $A_x(S)$ when we reverse the
lift rules. For instance, an exceptional curve of nonzero defect
cannot join two balanced curves, since its label would have been
their sum. Contracting a curve with two neighbours, one of them
balanced, preserves the other label modulo the subgroup generated
by the balanced label. The case of one neighbour is the inverse
of a blowup at a smooth point. Thus the refinements used below
keep distinct balanced curves disjoint. Throughout these calculations
$[k]_Q$ is a Laurent polynomial, so no division by $1-Q$ occurs.

It remains to find simultaneous lifts which, when transported
to a ruled model of each surface, give zero contribution there.
The next section constructs the only lifts for which this is
an issue, those on the two-ended curves.

\section{A common primitive for all the surfaces}\label{prim}

For a two-ended curve $C$ we must solve \eqref{compat} and at
the same time control the residues on every surface containing
$C$. A primitive of the residue form chosen separately on each
surface would leave the compatibility relation unexplained. We
instead produce all the primitives from the same ambient Bernstein
identity. Evaluating that identity at $s=-q$ gives the primitives,
and differentiating it once gives their compatibility.

\begin{lemma}\label{ambient}
Let $\Omega=\dd x_1\wedge\cdots\wedge\dd x_n$. There are rational
$(n-1)$-forms $\xi,\zeta$ on $X$ with poles only on $f=0$, and
regular functions $H_0,H_1$ on $X$, such that
\begin{align}
 \dd(f^{-q}\xi)&=f^{-q}\Omega-f^{1-q}H_0\Omega,\label{firstid}\\
 \dlog f\wedge f^{-q}\xi&=-\dd(f^{-q}\zeta)-f^{1-q}H_1\Omega .
 \label{secondid}
\end{align}
\end{lemma}
\begin{proof}
Near $s=-q$ write $D(s)/b_{f,x}(s)=\sum a_\beta(x,s)\partial^\beta$.
Transposing in \eqref{bern} by the product rule gives
\[
 f^s\Omega=\dd(f^s\xi(s))+f^{s+1}H(s)\Omega,\qquad
 H(s)=\sum_\beta(-\partial)^\beta a_\beta(x,s).
\]
Here the transposition is the product-rule identity in
Section~\ref{prelim}, used with no cutoff.
The expressions $f^{-s}\partial^\gamma f^{s+1}$ are single-valued
with poles of bounded order along $f=0$ and polynomial dependence
on $s$. Thus $\xi(s)$ is regular in $s$ at $-q$.
After division by $f^s$ the differential is
$\dd+s\,\dlog f\wedge$. Differentiating this operator in $s$
is what produces the extra logarithmic factor in the second identity.
Indeed, differentiation gives
\[
  \dlog f\wedge\xi(s)=
 -(\dd+s\,\dlog f\wedge)\partial_s\xi(s)-f\partial_sH(s)\Omega .
\]
Evaluating both identities gives the lemma with
$\xi=\xi(-q)$, $\zeta=\partial_s\xi(-q)$ and
$H_j=\partial_s^jH(-q)$.
\end{proof}

The error terms in both identities have logarithmic order
at least $\delta_i+N_i=N_i>0$ in \emph{every} balanced coordinate.
They consequently disappear from all the simultaneous constant
coefficients below. There is no hypothesis of acyclicity on the
local complement.

\subsection{Taking the constant term in the normal variables}
At the generic point of a balanced surface $S$ take normal parameters
$z_i$, $i\in J$,
in some order. Extract the coefficient of multidegree zero containing
all $\dlog z_i$ in $f^{-q}\xi$, with sign normalized so that the
resulting one-form $\eta$ satisfies
\[
                              \dd\eta=\rho .
\]
The forms are taken on the effective root cover, the field
extension generated by a single branch of $\rho$ in a rational
volume frame. They transform by the same character.

The primitive itself may depend on the parameters. We claim
that its class modulo exact meromorphic forms is intrinsic,
which will suffice to compare residues after a birational change.
Indeed, the Laurent exponents in the normal variables are integral
because $qN_i=\nu_i$, and \eqref{firstid} shows that the
differential has no negative multiindices. Each term with a negative
exponent is therefore closed and exact by contraction with
$z_i\partial_{z_i}$ divided by that exponent. One may use the
first negative exponent on each such term. The pole orders are
bounded and division preserves convergence on smaller charts. For the remaining
terms write $z_i'=u_i z_i$. The coefficient of a normal logarithmic
differential in any changed base differential vanishes on $S$, and
$\dlog z_i'$ has the same normal part as $\dlog z_i$ there.
Positive exponents cannot enter the constant coefficient.
Finally extraction from an exact form gives an exact form since a
normal differentiation contributes its exponent, zero in this degree.

This argument works in regular coordinates at the generic point,
including between ambient models identical there. Choose rational
parameters lifting separating coordinates of $S$. All coefficients
and the exact differences above are rational on the root cover
because
only a finite normal jet is needed after clearing the poles. At
a generic unmarked curve in an ambient SNC chart with just the
active components there is a regular representative, hence the
residue there is zero.

\subsection{The compatibility equation at a neutral puncture}
On $S_i$ let $\eta_i$ be this primitive. For a two-ended curve $C$ set
$h_i=\Res_C\eta_i$. The residue is the constant Laurent
coefficient in the normal logarithmic differential. It is
well-defined by the same contraction argument, since
$\dd\eta_i$ has at worst a simple pole along $C$.
Up to sign, $\dd h_i$ is the residue of $\rho_i$.
Put the two nonneutral ends at $0,\infty$ in a coordinate $v$.
Let $\alpha$ be the defect at zero. From the divisor of the
$b$th power we obtain, on a branch,
\[
        \dd h_i=c v^{\alpha-1}\dd v,\qquad
        h_i=c v^\alpha/\alpha,\qquad c\ne0,\quad\alpha\notin\Z .
\]
There is no additive constant because the endpoint inertia on
the chosen connected cover acts nontrivially. In particular $h_i$
does not vanish at a neutral puncture $j$. The residue $r_{ij}$
of $\eta_i$ along the cut by $E_j$ is locally constant, since
$\dd\eta_i$ is regular at its generic point. At the intersection
of $C$ with $E_j$ take both residues on the same branch. Since
both residues transform by the same character, the ratio
\begin{equation}\label{k}
                   k_{ij}=\frac{r_{ij}}{h_i(C\cap E_j)}
\end{equation}
is independent of this branch. At this stage $k_{ij}$ is only
known to be a complex number. The same description of $h_i$ and
of the ratio applies to any two-ended curve on a smooth SNC model,
using the primitive on the common function field.

\begin{lemma}\label{corner}
The ratios \eqref{k} on the original surfaces satisfy \eqref{compat}.

On a smooth marked model as in Section~\ref{moves}, consider a
two-ended curve $C$ and a point $P$ of $C$ away from its ends.
For a blowup at $P$ assume that every unmarked polar branch of
the primitive through $P$ has zero residue on the local root sheet.
For the addition of an ordinary mark assume that it meets $C$
transversely at a point away from the other marks and has zero
residue there. Under these hypotheses the ratios obey the three rules
of Section~\ref{moves}.
\end{lemma}
\begin{proof}
\emph{Compatibility.}
Order the local labels $1,\ldots,n-1,j$, and absorb the unit
of $f$ into a coordinate. Let $A_i$ be the all-zero coefficient
of $f^{-q}\xi$ in the wedge of logarithmic differentials omitting
$i$, with no sign. All exponents are integral, including the
neutral one. Thus $k_{ij}=A_i/((-1)^{n-1-i}A_j)$.
By \eqref{secondid} the top zero coefficient of
$\dlog f\wedge f^{-q}\xi$ vanishes. Indeed, the error has positive
active orders, and the differential contributes only a multiple
of a vanishing exponent. Thus
\[
        \sum_{i=1}^{n-1}(-1)^{i-1}N_i A_i+
                           (-1)^{n-1}N_j A_j=0.
\]
Dividing by $(-1)^{n-2}A_j$ gives precisely \eqref{compat}.

\emph{Behaviour under blowup.}
At $P$ the root is unramified, since the divisor of $\Psi$
there is $-bC$. Work on one sheet over a small bidisk with
coordinates $(z,v)$ and $C=(z=0)$. Write $\eta$ for the
primitive and $h(v)=\Res_C\eta$ for the constant Laurent
coefficient of $\dlog z$.
The form $\rho-\dd(h(v)\dlog z)$ is holomorphic, since the two
simple poles have the same residue. Take a holomorphic primitive
$\lambda$ of this difference. Then
\[
                  \kappa=\eta-h(v)\dlog z-\lambda
\]
is closed meromorphic with zero residue along $C$. For the blowup
$\sigma$ at $P$ with exceptional $E$ we have
\[
       \Res_E\sigma^*\kappa
        =\sum_D\operatorname{mult}_P(D)\Res_D\kappa ,
\]
where $D$ runs over the local polar branches. Indeed, a general
line through $P$ lifts transversely to $E$ at a general point.
Integrate $\kappa$ around the boundary of a small disk in this
line and translate the disk slightly. The boundary stays in the
complement of the poles, so the integral is unchanged by closedness.
A general translate meets each branch $D$ transversely in
$\operatorname{mult}_P(D)$ points. The one-variable residue theorem now
gives the formula, even for higher poles.

Only the marked transverse branch, if present, can contribute to
the sum. Its residue is that of $\eta$. The term $h(v)\dlog z$
contributes $h(P)$ to the exceptional residue and the residue
along the strict transform of $C$ is still $h$. Dividing by
$h(P)\ne0$ gives the new ratio $1$ away from the other marks
and $1+k$ at a neutral corner of ratio $k$. A transverse mark
added with zero residue has ratio $0$ by \eqref{k}.
\end{proof}

The residue hypothesis is necessary even for a curve of label
$e$. For example, if $\ell_C=0$, a blowup at an ordinary point
of a two-ended $C$ under the hypotheses of the lemma creates
an exceptional curve of label $e+\ell_C=e$ with ratio $1$.
At the next blowup of its intersection with $C$ the ratio is
$2$. Forgetting that exceptional curve would give the wrong
ratio $1$.

The lemma leaves one arithmetic question. Why must the complex
number \eqref{k} be an \emph{integer} representing the correct
label in $\Lambda$? We will answer this on a ruled model of each
surface in Section~\ref{end}. The intervening sections construct
these models.

\section{Producing a ruling by adjunction}\label{ruling}

The purpose of a ruling is to reduce the angular calculation to
a projective line with one or two distinguished points. A
horizontal curve is a curve dominating the base of the ruling.
We need every horizontal curve except the distinguished sections
to have ordinary label $e$ and zero residue of the primitive, so
that it can be marked or omitted without affecting the calculation.

We first give a criterion that covers $q\ge1/2$ and a second case
in which the normalized orders of the residue are half-integral.
For a prime divisor $V$ on any normal birational model of $S$,
compute the order of a rational pluricanonical form in an ordinary
canonical frame at the smooth generic point of $V$.

\begin{proposition}\label{rule}
Fix a balanced surface $S$ as in Section~\ref{terms}. Suppose
either $q\ge1/2$ or
\begin{equation}\label{halforders}
       \tfrac1b\ord_V\Psi\in \tfrac12\Z
       \quad\text{for all such }V .
\end{equation}
Then $S$ admits a rational ruling
$S\dashrightarrow B$ with one or two distinguished sections.
Every other horizontal valuation has label $e$ and zero
$\eta$-residue. Over a general base point, in a fibre coordinate
$u$ placing the sections at infinity or at zero and infinity,
\begin{equation}\label{scale}
                \rho=c(t)u^\gamma\,\dlog u\wedge\dd t,\qquad
                        \gamma\ne0 ,
\end{equation}
where $t$ is a base parameter and a branch is understood.
For a single section $\gamma=1$. If the original surface maps to
a curve, the ruling is its normalized Stein fibration.
\end{proposition}

\begin{proof}
We follow $S$ until the first contraction that changes its
generic point. Adjunction makes the restriction of the log
canonical class negative on the contracted curves. The key
numerical observation is that each fractional boundary component
on $S$ has coefficient at least $1/2$. This will bound the number
of horizontal curves.

\emph{Step 1. The adjunction formula.}
Use the relative minimal model program of \cite[Lemma~5.2]{E}
with boundary $\Delta$ consisting of all exceptional labels with
coefficient one and strict labels with coefficient $\min(1,qN_i)$.
Subtracting a sufficiently small positive multiple of $\divi f$
makes the pair klt without changing the relative class. Since the
base morphism is birational, the perturbed boundary is relatively
big. We may thus choose a terminating program with scaling
\cite[Corollary~1.4.2]{BCHM}, as in \cite[proof of Theorem~2.4]{NX}.
The models for the original boundary are $\Q$-factorial and dlt,
and $K+\Delta$ is relatively nef on the final model.
Follow $S$ as long as an open
neighbourhood of its generic point is unchanged. On the current
model $Y'$ use the same letter for the normal surface and put
\[
       T=(K_{Y'}+\Delta)|_S=K_S+\Theta
\]
by dlt adjunction \cite{K}. Each component $C$ of the reduced
boundary $\lfloor\Theta\rfloor$ is cut out by one further
component $E(C)$ of $\lfloor\Delta\rfloor$ with multiplicity one at
its generic SNC point. The following equality holds as divisors,
\begin{equation}\label{theta}
          \tfrac1b\divi_S\Psi+\Theta=\sum_C\delta_{E(C)}C .
\end{equation}
Indeed in the ambient space $\Omega^b/f^p$ has divisor $-b\Delta$
plus $b$ times the floor defects. Use a further even power clearing
Cartier indices and remove the local equations of the floor
defects. The active defects are zero, and the residue of the
remaining log frame gives the different by its definition.
In either case of the proposition all fractional coefficients of
$\Theta$ are at least $1/2$. For $q\ge1/2$ this follows from
the initial coefficients and the different formula
$(m-1+\sum n_i\beta_i)/m$. Under \eqref{halforders}, use
\eqref{theta} instead. A curve $V$ with fractional coefficient
does not occur on the right, hence its coefficient is
$-\ord_V\Psi/b=1/2$. This applies on every model reached before
the generic point changes. No lower bound on the strict
coefficients is needed in this second argument. For $b=1$
the identity excludes fractional coefficients altogether.

\emph{Step 2. Curves outside the boundary.}
At the generic point of a curve of $S$ off
$\operatorname{Supp}\Theta$, the ambient pair is SNC with only the
active components. Indeed the index argument of
Lemma~\ref{index} applies at this codimension-one point of the
minimal lc centre $S$. For a local index $m$ the index cover
has a unique point with unchanged residue field. The homogeneous
elements of nonzero degree are nilpotent modulo
the maximal ideal since an invertible power would trivialize a
smaller index. The cover is dlt by purity over the SNC locus and
multiplication of discrepancies. Two lifts of $S$ through this
point would intersect in a smaller lc centre. Thus the restriction
has degree $m$ and is totally ramified in codimension one.
Residue adjunction gives $m(1-\theta)\le1$, so $\theta=0$
forces Cartier index one. Extra fractional branches are excluded
by effectiveness of the different. The active Cartier equations
cut a generically reduced complete intersection in the
Cohen--Macaulay ambient space, hence the smooth germ of $S$
itself. Regularity of the quotient in the expected dimension
gives ambient regularity. This proves the assertion, hence also
the label $e$ and zero residue in the ordinary frames.

\emph{Step 3. Existence of a first contraction.}
On the final model $\pi:Y_{\min}\to X$ put
$D=K_{Y_{\min}}+\Delta-q\divi(f\circ\pi)$, using $\pi^*\Omega$ for
the canonical divisor. Then $D$ is relatively nef and $\pi_*D\le0$.
By \cite[Lemma~3.39]{KM}, $-D$ is effective and its support is a
union of fibres. A surviving balanced prime has coefficient zero
in $D$, so its image meets $U=X\setminus\pi(\operatorname{Supp}D)$.
Over $U$ the dlt pair is crepant to $(U,q\divi f)$, with that
prime of log discrepancy zero. Thus at a closed point of its
image in $U$ the log canonical threshold is $q$.

For a nonnegative smooth cutoff $\chi$ supported in $U$ and
equal to one near this point, resolution gives
$\int |f|^{2s}\chi\to\infty$ as real $s\downarrow-q$.
Multiplying by $|b_{f,x}(s)|^2$ and transposing \eqref{bern}
and its conjugate expresses the product as an integral of
$|f|^{2(s+1)}$ against a smooth compactly supported test function
polynomial in $s$. This holds first for $s\gg0$ and then by real
analyticity for $s>-q$. The shifted integral stays bounded, contrary
to $b_{f,x}(-q)\ne0$. Thus no active prime survives, forcing a
first change at the generic point of $S$.

\emph{Step 4. The image of the surface.}
Let $g:Y'\to Z'$ be the first extremal contraction changing the
generic point of $S$, including the contracting side of a flip.
If $\dim g(S)=2$, the surface $S$ is minimal among the lc centres
meeting a general fibre over $g(S)$, as no proper subcentre dominates
$g(S)$. By \cite[Proposition~25]{dFKX} it is the unique such
minimal centre, so every floor label meeting that fibre contains
$S$. All these components have zero defect. Hence the degree of
$K+\Delta$ on a contracted curve there is zero by \cite[(66)]{E},
a contradiction.

If $\dim g(S)=1$, a general connected fibre $A$ of the Stein
factor satisfies $T\cdot A<0$. Thus $A\simeq\PP^1$ and
$\Theta\cdot A<2$. Equation \eqref{theta} requires a horizontal
component of $\lfloor\Theta\rfloor$ of negative defect.
It is a section since it alone contributes at least one to
$\Theta\cdot A$. Every further horizontal boundary component
contributes at least $1/2$ per sheet, so at most one more occurs
and it too is a section. The first section splits the rational
generic fibre. The remaining horizontal curves
have the properties just proved. If $S$ originally maps to a
curve, this is necessarily the case at hand. Both Stein bases
correspond to the algebraic closure of the function field of that
curve in $\C(S)$.

It remains to consider the case $g(S)$ is a point. Then $-T$
is ample. Every component of $\lfloor\Theta\rfloor$ is ample
as well. The ambient divisor cutting it out has positive degree
on a general complete intersection curve of $S$, hence is $g$-ample
by relative Picard number one. Its cut is connected by ampleness.
Distinct components of the same cut are disjoint by dlt, since
any meeting would contain an lc centre with generic SNC chart.
Adjunction to a component of $\lfloor\Theta\rfloor$ gives a smooth
rational curve meeting at most one other such component since
$T$ is negative there. All components meet one another, and
\eqref{theta} requires one of negative defect. Thus the reduced
boundary has one or two components.

\emph{Step 5. Pencils and torus actions when $S$ contracts to a point.}
If there are two components, they are $\Q$-linearly proportional.
Numerical proportionality follows by restriction, and a small
decrease of the dlt boundary gives a klt log Fano surface, so
$H^1(\OO_S)=0$. Thus numerically trivial line bundles are torsion.
Use a rational function with divisor a positive
multiple of one component minus a positive multiple of the other.
Its only base point is the transverse SNC corner. Resolve the
monomial pencil there by toric blowups, marking each exceptional
with crepant coefficient one. The ray on which the two generating
monomials have equal order gives a horizontal exceptional curve.
On a general connected fibre the log degree remains
negative, since $-T$ is ample downstairs. Thus this fibre is
rational, the horizontal exceptional is a section, and at most
one fractional section remains. The log degree identity gives
a nonzero defect on the exceptional section, equal to $-1$
or to the negative of the fractional section's defect.

If there is just one component, the pair is purely log terminal
and Lemma~\ref{scalelemma} below supplies a torus action.
Indeed, by Step~2 the complement of $\operatorname{Supp}\Theta$
in $S$ lies, up to finitely many points, in the ambient SNC open
with only the active components. Resolve the ambient model
preserving this open. Lemma~\ref{periods} uses only the SNC
charts along the cycle and requires no principalization of the
ideal of $x$. It gives the required vanishing on this open.

Choose a one-parameter subtorus pairing nontrivially with the
scaling character and divide by its finite ineffective kernel.
On a proper equivariant resolution of the rational quotient,
all boundary and exceptional components are invariant by
connectedness. The generic open orbit is a $\Gm$-torsor, split
by Hilbert's theorem~90. Its completion has two fixed rational
points, giving the distinguished sections. Every horizontal
divisorial valuation is a closed point of this proper generic
curve. An invariant horizontal curve gives a fixed point, so
away from the two sections every such valuation is represented
on $S$ off the boundary. Step~2 gives label $e$ and zero residue.

Finally \eqref{scale} follows from the divisor on the generic
projective line, or in the torus case from the character.
All remaining horizontal valuations have the asserted ordinary
data by the codimension-one observation.
\end{proof}

\section{A torus action from a vanishing period}\label{torus}

Suppose the reduced boundary in Step~5 consists of a single ample
curve $H$. We will construct a vector field $v$ tangent to the
boundary with $\mathcal L_v\rho=\rho$. Locally this amounts to
finding a logarithmic primitive $\iota_v\rho$ of $\rho$. The
period obstruction gives exactness in cohomology. Two vanishing
arguments will turn it into the existence of a single global
primitive.

\begin{lemma}\label{scalelemma}
Let $(S,H+B)$ be a projective purely log terminal surface pair
with $H$ an ample prime and $B=\sum\beta_j B_j$,
$1/2\le\beta_j<1$. Suppose
\[
        \tfrac1b\divi\Psi=(-a-1)H-B,\qquad a>0.
\]
If the root class vanishes on the smooth complement of
$D=H+\sum B_j$, possibly with finitely many more points deleted,
then an algebraic torus preserves $H+B$ and scales $\Psi$ with
nonzero weight.
\end{lemma}
\begin{proof}
\emph{Step 1. The logarithmic complex.}
We use sheaves of complex vector spaces in the analytic topology.
The terms of our complex are coherent, and the differential is
$\C$-linear.
Off a finite set $\Sigma$ containing the singularities, non-SNC
points and additional omissions, use the logarithmic complex
with coefficients in $\OO(-K_S-D)$ and differential in an
inverse logarithmic volume frame $\omega^{-1}$ given by
\[
            \nabla=\dd+\tfrac1b\dlog(\Psi/\omega^b)\wedge .
\]
On the complement of $D$ multiplication of coefficients by
$\rho/\omega$ identifies this complex on the root cover with
the ordinary de Rham complex. Downstairs it computes cohomology
with the rank-one coefficients of the root form, since the
residues $-a,1-\beta_j$ are not positive integers. To check the
comparison along $D$, locally remove the unit
by a holomorphic gauge. In a normal variable the differential
on a monomial of exponent \(m\geq0\) is the corresponding
exterior multiplication with scalar \(m\) plus the residue.
For the multivariable complex a nonzero such scalar gives a
contracting homotopy. The only possible surviving multidegree
is minus the vector of residues. If it is integral, it belongs
to the nonnegative lattice since no residue is a positive integer.
The exterior algebra in that degree is the same as for the
punctured chart. In this complex the root form is represented
by the section $1$ in degree two, since the logarithmic canonical
bundle and its inverse cancel. Its class vanishes on
$S\setminus\Sigma$ by hypothesis, since pullback of the local
system to the finite cover of the complement is injective on
cohomology by transfer. Extend the terms reflexively and push forward
the differential to obtain $\mathcal A^\bullet$ on $S$.

\emph{Step 2. Extension over the omitted points.}
The obstruction to vanishing of the global class lies in
analytic hypercohomology with supports. We show that
\begin{equation}\label{support}
             \HHH^2_{\Sigma}(S,\mathcal A^\bullet)=0.
\end{equation}
At a quotient point take the small quasi-\'etale smooth surface chart.
The pulled-back pair is still purely log terminal by the ramification
formula. The invariant pushforward is the given complex by
reflexivity. Finite pushforward and taking invariants are exact
and commute with the calculation of supports over the point, so
it suffices to work on the smooth chart.
At a point of $H$ its lift is smooth. Adjunction gives
$\sum\beta_j(B_j\cdot H)_0<1$, so there is at most one further
germ, smooth and transverse to the lift of $H$.

Away from $H$ the reduced equation $R$ of the other branches
has klt pair $(\C^2,\frac12\divi R)$. Thus $R$ is analytically
weighted homogeneous up to a unit. We give the local argument
since the weights will control the cohomology with supports.
The first blowup bounds the multiplicity by three. In multiplicity two
use Weierstrass preparation and complete the square. Three
distinct tangents give the ordinary triple point by straightening
two axes and rescaling one by a unit. With double and single
tangents split off the smooth transverse branch $x=0$ and
complete the square on the other sheets, giving $x(y^2+x^k)$.
With triple tangent write
$R=y^3+A(x)y+B(x)$, $\ord A\ge3$, $\ord B\ge4$.
The joint bounds $\ord A\ge4$, $\ord B\ge6$ would violate klt
by weights $(1,2)$. Otherwise the weighted initial part is one of
\[
                    y^3+x^4,\quad y^3+x^3y,\quad y^3+x^5 .
\]
All further terms have higher weight. In weights normalized to
degree one the socle degree of the Jacobian ring is
$2-2(w_x+w_y)<1$. Successive weighted coordinate changes therefore
remove the higher terms to any finite order, and analytic finite
determinacy finishes.

Choose positive integral Euler weights for the reduced local germ.
Each factor $R_j$ is homogeneous up to a unit, as the connected
scaling group preserves each branch. After a unit gauge, contraction
by the Euler field $E$ on the first differential gives
\[
      \iota_E\nabla=E+c,\qquad
      c=\sum_j\delta_j\deg_w R_j < w_x+w_y .
\]
Here $\delta_j$ is the logarithmic residue, $-a$ on $H$ and
$1-\beta_j$ on $B_j$. At SNC points take both weights one.
At other points $c\le\deg_w R/2<w_x+w_y$ by klt.
The reflexive terms on a smooth surface are locally free, so have
no local cohomology in degrees below two. In the spectral sequence
with first page $H^j_0(\mathcal A^i)$ the only potential
contribution to \eqref{support} is therefore the kernel of
$H^2_0(\mathcal A^0)\to H^2_0(\mathcal A^1)$.
Contraction by $E$ shows that this kernel is zero. Indeed
$E+c$ acts injectively on $H^2_0(\OO)$. In the punctured
bidisk \v Cech quotient the doubly negative Laurent terms
$x^{-k}y^{-l}$, $k,l\ge1$, have eigenvalues
$c-kw_x-lw_y<0$. Contraction by $E$ is regular on logarithmic
forms. This proves \eqref{support}.

\emph{Step 3. A global logarithmic primitive.}
By \eqref{support} the class of $1$ vanishes globally.
In the spectral sequence
$E_1^{i,j}=H^j(S,\mathcal A^i)\Rightarrow
\HHH^{i+j}(S,\mathcal A^\bullet)$, the only possible incoming
differential to $(2,0)$ beyond $d_1$ is $d_2$ from $(0,1)$.
We kill its source. Put
$\Delta_0=\sum(2\beta_j-1)B_j$. This divisor is effective and klt and
\[
 A=(-K_S-D)-(K_S+\Delta_0)\sim_{\Q}(1+2a)H
\]
is ample. Put $M=-K_S-D$. On a log resolution $\mu:V\to S$
of the fractional and exceptional supports,
\[
       \mu_*\OO_V(K_V+\lceil\mu^*A\rceil)=\OO_S(M).
\]
Indeed, if $\divi(g)+M\ge0$, its pullback plus
$K_V-\mu^*(K_S+\Delta_0)$ has all coefficients greater than $-1$.
Rounding up gives the required section upstairs. Conversely the
nonexceptional inequalities suffice by normality, since the
coefficients of $\Delta_0$ are in $[0,1)$. Kawamata--Viehweg
vanishing for the nef and big pullback with SNC fractional part
and the Leray injection give $H^1(S,\OO_S(M))=0$.

By GAGA the same vanishing holds for $\mathcal A^0$ analytically.
Thus $1$ is in the image of $d_1$. A primitive in degree one is a
contraction
\(\iota_v\rho\) with a logarithmic vector field \(v\), in the
inverse volume frame used above. Its equation is
\(\dd(\iota_v\rho)=\rho\). Hence \(\mathcal L_v\rho=\rho\) and
$\mathcal L_v\Psi=b\Psi$. The vector field extends by normality
and is algebraic by GAGA. Tangency at the generic points implies
that it preserves the prime ideals of the branches.

Let $G$ be the identity component of the automorphism group
preserving these branches. For $g\in G$ the ratio $g^*\Psi/\Psi$
is constant by equality of divisors and projectivity. This gives
an algebraic character whose differential takes the value $b$
on $v$. The group $G$ is linear since it preserves a very ample
Cartier multiple of $H$. A character is trivial on the unipotent
radical and on the derived group of the reductive quotient.
Our character is therefore nontrivial on a torus in $G$.
\end{proof}

\section{The reduced boundary and two opposite perturbations}\label{opp}

For $0<q<1/2$ the boundary of Section~\ref{ruling} may contain
a strict transform of coefficient less than $1/2$. Consequently
even a rational fibre could carry several fractional points,
and the argument giving a ruling with at most two distinguished
sections breaks down.

We therefore start again on the original resolution with the
whole reduced boundary. This restores the coefficient bound,
but the generic point of $S$ can now survive on the minimal model.
To force a contraction we lower the coefficients of the positive
and the negative defects separately. The resulting programs follow
the same contractions. Reading adjunction for both at once will
either produce the desired ruling or reduce the problem to a pair
of curves on a surface. Section~\ref{cover} resolves that last
case.

\subsection{From the reduced boundary to a simultaneous program}
On the original resolution let $D$ be the whole reduced total
transform. With $K$ the divisor of the volume and with all labels
carried along by strict transform, put
\[
 P=\sum_{\delta_i>0}\delta_i E_i,\qquad
 M_-=\sum_{\delta_i<0}(-\delta_i) E_i.
\]
Then
\begin{equation}\label{full}
       K+D-q\divi f=P-M_- .
\end{equation}
Run a $K+D$ minimal model program over the original smooth
neighbourhood $X$. If the generic point of a balanced surface
first changes at a step of this program, the contraction part of
the proof of Proposition~\ref{rule} applies. Indeed, the floor
now includes \emph{all} strict transforms, and the other coefficients
of the different are standard, $1-1/m$ for $m\ge2$.
In particular the lower bound $1/2$ needed for
Lemma~\ref{scalelemma} is available. The only step of the proof
we cannot invoke is Step~3, which forced a first contraction.

On the full minimal model $Y$, $K+D$ is semiample over $X$.
Indeed, for $0<\lambda\ll1$ the pair with boundary
$D-\lambda\divi f$ is klt. For a sufficiently divisible $k>1$,
$k(K+D)$ is Cartier and its difference with
$K+D-\lambda\divi f$ is relatively nef and big, since the base
morphism is birational. Apply relative basepoint-freeness
\cite[Theorem~3.24]{KM}.
The induced map $h:Y\to T$ is crepant for the log canonical
modification $(T,D_T)$, so $K+D=h^*(K_T+D_T)$.
No component of $D_T$ with centre through $x$ is balanced.
Indeed the modification restricts to the affine
neighbourhood chosen in Section~\ref{prelim}. By
\cite[Theorem~1.3]{BSZ} the negative of each retained slope is a
root of its algebraic Bernstein polynomial, hence of $b_{f,x}$ by
\eqref{bern}. This includes positive-dimensional centres. Shrink
$X$ to discard centres missing $x$.

Although no balanced prime is retained on $T$, there may still
be such primes on $Y$. We now eliminate them. Over $T$ run
the two programs
\begin{equation}\label{two}
             K+D-\varepsilon P,\qquad
             K+D-\varepsilon M_- ,
\end{equation}
where $\varepsilon>0$ is rational and sufficiently small that the
lowered coefficients stay positive. We can choose the \emph{same}
steps for both. In fact, \eqref{full} and crepancy imply that
$P-M_-$ is pulled back from $T$. This equality persists by
pushforward through a divisorial contraction and by the
codimension-one identification through a flip. Thus the two
classes are negative on the same rays and relatively ample on
the same flipped models. Both pairs start dlt and remain dlt.
For a terminating choice with scaling, subtract a further tiny
multiple of $\divi f$ from the first boundary. The resulting
klt pair has big boundary over the birational base, and the
relative class is unchanged \cite[Corollary~1.4.2]{BCHM}.
The full pair remains crepant lc. The pullback equality for
$K+D$ pushes through each step and can be compared on a common
resolution. The full pair is dlt off
$\operatorname{Supp}P\cap\operatorname{Supp}M_-$, since one of
the lowered boundaries agrees with it there.

On the final model $-P$ and $-M_-$ are nef over $T$.
Each support is a union of fibres over $T$. Indeed, if a connected
projective fibre meets the support without being contained in it,
some irreducible component meets the support properly. Cutting
that component by general hyperplanes gives a contracted complete
curve of positive intersection with the divisor, a contradiction.
Every point of $D_T$ lies on a retained positive or negative
component. The strict transform of this component maps onto it
by properness, so the entire fibre lies in the corresponding support.
Thus no balanced prime survives, and each remaining surface has
a first change at its generic point.

\subsection{Adjunction at the first change}
Let $g$ be this first contraction, including the contracting side
of a flip. Our surface $S$ is a normal lc centre of both pairs.
Every remaining component of the reduced boundary has coefficient
one in at least one of the two pairs.

Put $P_S=P|_S$ and $M_S=M_-|_S$, and denote the differents
of the two pairs in \eqref{two} by $\Theta_P$ and $\Theta_M$.
We compute both using the same flag of active components. As
in \eqref{theta}, take a sufficiently divisible even power of
$\Omega^b/f^p$ and divide out the local equations of its divisor
relative to each log canonical bundle before taking residues.
The divisors $P$ and $M_-$ are $\Q$-Cartier and neither contains
$S$, so these equations restrict to the corresponding multiples
of $P_S$ and $M_S$. This gives equalities of divisors
\[
 \begin{aligned}
 \tfrac1b\divi_S\Psi+\Theta_P&=(1-\varepsilon)P_S-M_S,\\
 \tfrac1b\divi_S\Psi+\Theta_M&=P_S-(1+\varepsilon)M_S .
 \end{aligned}
\]
Hence $\Theta_0:=\Theta_P+\varepsilon P_S
=\Theta_M+\varepsilon M_S$. For $0<\lambda\le\varepsilon$,
the pair with boundary $D-\lambda P$ is dlt by interpolation
between the dlt and lc endpoints. Indeed, off the SNC locus
the positive log discrepancies at $\varepsilon$ remain positive.
Its different on $S$ is $\Theta_0-\lambda P_S$ by the same
calculation. Thus $(S,\Theta_0)$ is lc by continuity of log
discrepancies, and
\begin{equation}\label{oppadj}
 \frac1b\divi_S\Psi+\Theta_0=P_S-M_S,\qquad
                  K_S+\Theta_0\sim_{\Q,g}0 .
\end{equation}

We describe the curves in $\lfloor\Theta_0\rfloor$. For a
component of the ambient boundary outside the active set, use the
pair in which that component has coefficient one. Each component
of its cut on $S$ is an lc centre, hence generically SNC. All
other coefficients are
positive, so there is no further label there. Every such cut is
reduced, including the cuts by any extra balanced labels, and the
positive and negative cuts have no common component.
These cuts are precisely the components of
$\lfloor\Theta_0\rfloor$. The remaining coefficients are standard
orbifold coefficients, since away from those cuts the ambient
pair has reduced boundary and is dlt.
Where the different is zero the ordinary-label and zero-residue
conclusion of Section~\ref{ruling} applies.

A \emph{mixed corner} is an intersection of a positive and a
negative cut. Since $S$ is klt, take a smooth quotient chart
\'etale in codimension one. The pullback pair is lc. The first
blowup bounds the total boundary multiplicity by two, so each
of the two reduced curves lifts to a single smooth branch and
there is no further boundary at the point. Tangency would put
three reduced branches through a point after the blowup. Thus
the lifts are transverse. Their signs distinguish the axes,
so the group preserves each and acts diagonally in equivariant
parameters. In the absence of pseudoreflections, either character
is faithful. The quotient is therefore cyclic toroidal, and
invariance of the logarithmic volume makes $K_S+\Theta_0$
Cartier near the corner.

\emph{The image of $S$.}
Both $P$ and $M_-$ have positive degree on every contracted
curve by \eqref{two}. The case $\dim g(S)=2$ is impossible. Indeed,
in the pair lowering $P$, $S$ is the minimal lc centre meeting
a general fibre over its image, by \cite[Proposition~25]{dFKX}
as in Section~\ref{ruling}. Thus no $M_-$ label meets that
fibre, a contradiction. If $\dim g(S)=1$, on the general
connected fibre $A$ one has $\deg\Theta_0|_A=2-2g(A)$ and
both signed cuts meet $A$. Hence $A$ is a projective line with
two sections of opposite nonzero defects. This is the required
ruling.

Suppose $g(S)$ is a point. Every component of
$\lfloor\Theta_0\rfloor$ is ample, as in Section~\ref{ruling}.
Distinct components of a given cut would be disjoint by dlt for
the pair in which the cutting divisor has coefficient one, so
each cut is irreducible. Any two components meet, and no three
meet by log canonicity. Adjunction gives degree zero on each
component, with coefficient one at every intersection with
another reduced component. Since both signs occur, each component
is rational and has at most two such points. Thus there are at
most three components.

If there are three, choose two of the same sign or one of
nonzero defect and one balanced. They lie in the floor of a
common dlt pair and meet at a single SNC point. The surface is
of Fano type by decreasing the boundary of either pair slightly.
Thus we may again form the pencil of proportional multiples as
in Section~\ref{ruling}. The exceptional curve where the two
generating monomials have equal order is horizontal. Its defect
is a positive linear combination of the two chosen defects,
hence nonzero. The third component is horizontal since it meets
both at distinct points. The crepant degree formula \eqref{oppadj}
on a general connected fibre yields a rational curve with exactly
these two sections, of opposite defects.

This leaves precisely two components of the reduced boundary,
ample rational curves $H,P_0$ of defects $-a,c$, respectively,
with $a,c>0$, on a projective klt surface of Fano type. Thus
\begin{equation}\label{twopanels}
        \Theta_0=H+P_0+B,\quad K_S+\Theta_0\sim_\Q0,\quad
                   P_S-M_S=cP_0-aH.
\end{equation}
Here $B$ has standard fractional coefficients. The pair is dlt
off the one or two mixed corners.

\section{The index cover and the quadratic differential}\label{cover}

In \eqref{twopanels} the two curves have opposite defects.
The pencil through their intersections can therefore have sections
of defect zero, whereas \eqref{scale} requires a nonzero exponent.
We use this pencil to study the residue instead. Its periods will
either supply a torus action or imply the half-integrality condition
of Proposition~\ref{rule}.

\subsection{The index is at most two}
Let $\tau:S'\to S$ be the connected cyclic index cover of
$K_S+\Theta_0$. Take an $m$th root of a function with divisor
$m(K_S+\Theta_0)$, where $m$ is the least positive integer
making this divisor principal. The function cannot be a $d$th power
for any prime $d\mid m$, since taking divisors would contradict
minimality. Thus the cover has degree $m$ by Kummer theory.
At a component of $B$ of coefficient $1-1/r$ the valuation of
the function is congruent to $-m/r$ modulo $m$, so the ramification
index is $r$. There is no other divisorial ramification. We obtain
\begin{equation}\label{logprime}
  K_{S'}+H'+P'\sim0,\qquad H'=\tau^*H,\qquad P'=\tau^*P_0.
\end{equation}
A logarithmic volume $\Omega'$ has divisor $-H'-P'$.

At each corner the cover splits analytically, since the log
canonical divisor is Cartier there and a local unit has an
$m$th root. Away from the corners the pair upstairs is purely log
terminal by multiplication of discrepancies. Each of $H',P'$ is
therefore a disjoint union of smooth curves, hence irreducible by
ampleness. By adjunction to \eqref{logprime} the different on
either curve has coefficient one at each corner. Elsewhere it is
integral by the Cartier log canonical class, hence zero by pure log
terminality. Thus the curves are rational and meet exactly twice.
They lie in the smooth locus off the corners by the index formula
for a purely log terminal boundary. In particular
\[
                     m\,\#(H\cap P_0)=2 .
\]
Off $H'\cup P'$ the singularities are Du Val since $K_{S'}$
is Cartier there and $S'$ is klt.

\subsection{A pencil with two sections}
The function $h=\tau^*\Psi/(\Omega')^b$ has divisor
$b(cP'-aH')$. At each of the two base points of this monomial
pencil insert the ray on which the orders of the zero and pole
monomials agree, and take a minimal regular toric subdivision
containing it. A local unit has no effect on the subdivision.
Use identical subdivisions over all lifts of a given corner,
which is possible since the cover splits there. Elsewhere resolve
the Du Val points minimally. The deck group acts on the resulting
smooth surface $W$ by this choice and uniqueness of the minimal
resolution. Let $D'$ be the union of the two strict transforms
and all toric exceptionals over the corners. The corner
subdivisions are log crepant and the Du Val resolutions crepant,
so $\divi_W\Omega'=-D'$.

Each corner contributes one horizontal rational curve, corresponding
to that ray, since the unit restricts to a constant there and
the residual
character is nonconstant. The Stein base is rational, and
$K_W+D'\sim0$ on a general connected fibre gives genus zero with
the two horizontal curves as disjoint sections. The zero and pole
supports of $h$ are each connected, consisting of the central
strict transform and the two arms from the corners. Choose a Stein
coordinate $t$
with $h=\mathrm{const}\cdot t^l$, $l>0$ integral.
Using the two sections as $0,\infty$ of a fibre coordinate $u$,
\begin{equation}\label{tform}
 \Omega'=c_0\,\dlog t\wedge\dlog u,\qquad
 \tau^*\rho=c_1\,t^\alpha\dlog t\wedge\dlog u,\qquad
                         \alpha=l/b .
\end{equation}
Indeed the first coefficient is a function of $t$ by the fibre
divisor, and its logarithmic residue on the first section has
only the two simple poles and no zeros.

We claim $0<\alpha\le1$. By \eqref{tform} a section has
normalized order $\ord(\tau^*\Psi)/b=-1$ in the split corner chart,
and its neighbour over $t=0$ has order $\alpha-1$, since the
section meets a multiplicity-one component. Both curves occur
with the same incidence on a resolution downstairs. Indeed,
the minimal resolution of the cyclic toroidal corner gives the
minimal regular subdivision, and the further subdivision is
obtained by point blowups.

Suppose $\alpha>1$. Take a common smooth refinement by point
blowups of this resolution and the original surface, both
projective over the point $x$ \cite[Tag~0C5S]{Stacks}. When
the incidence is blown up, the new neighbour has normalized order
\[
                 -1+(\alpha-1)+1=\alpha-1 .
\]
Other blowups leave the current incidence unchanged. On the
original side realize each surface blowup by blowing up the
same point of the ambient resolution. The total transform stays
SNC and the strict intersection of the active components is the
blown-up surface. On the common model both curves have nonzero
order, hence both are cuts by Section~\ref{terms}. The section
gives one further balanced component and its neighbour gives a
component of defect $\alpha>1$ meeting it. Together with the $n-2$ active
components this contradicts Proposition~\ref{neutralcorner}.

We next describe the singular fibres, since their end components
will close up the cycles in the period calculation.
Over $\Gm$ every reducible fibre is a reduced chain of smooth
rational curves with $(-1)$-tips meeting the sections and
$(-2)$-curves inside. Indeed each component $A$ has $A^2<0$ and
\[
                      2p_a(A)-2=A^2-D'\cdot A .
\]
Thus $A$ is smooth rational with $A^2=D'\cdot A-2$.
The two sections meet distinct components, transversely in
multiplicity-one points. For $k$ components the square of the
reduced sum is at least $2-2k+2(k-1)=0$. By negative
semidefiniteness it is zero, so the sum is proportional to the
whole fibre, hence equal by the sections. The graph is a tree
with valence $-A^2$ at each vertex, as asserted. An irreducible
fibre there is smooth rational by the same degree calculation.
Both tips of a reducible fibre map onto actual curves of $S'$,
since the exceptionals over $\Gm$ are Du Val curves.

\begin{lemma}\label{charge}
There is at most one singular value over $\Gm$.
If there is one, then $\alpha=1$.
\end{lemma}
\begin{proof}
\emph{Vanishing on the required open surface.}
Write $\alpha=a_0/d$ in lowest terms and let $U$ be the
finite \'etale cover of $W\setminus D'$ defined by $z^d=t$.
On $U$ the second form in \eqref{tform}, with $t^\alpha=z^{a_0}$,
is a holomorphic two-form $\omega$. We show $[\omega]=0$ in
$H^2(U,\C)$.

Off $H\cup P_0\cup\operatorname{Supp}B$, the ordinary SNC
locus of the ambient pair along $S$ misses at most finitely many
points by Step~2 of Proposition~\ref{rule}. Resolve the ambient
model preserving this locus and apply Lemma~\ref{periods} to
the strict intersection there. Since $\omega^b$ is the pullback
of $\Psi$, its branch gives a map to the root cover on this open
set. Thus $[\omega]$ restricts to zero after removing from $U$
the lifts of the Du Val exceptional curves, the branches above
$B$ and finitely many points.

If $B\ne0$, then $m=2$. The involution preserves the pencil
and acts on its Stein base by a scalar, since it fixes $0$ and
$\infty$. A fixed point on a branch over $B$ with $t\in\Gm$
forces this scalar to be one. Such points exist because the
divisor of $h$ is supported on $H'\cup P'$. Lift the involution
to $U$ by fixing $z$. It exchanges the sections, since these lie over the
two lifts of the same corner. Thus $\omega$ changes sign, as
is seen by replacing $u$ by $c(t)/u$ in \eqref{tform}.
Away from the exceptional curves and a finite invariant set
of points the lifted branches are disjoint and smooth.
The localization sequence shows that the kernel in degree two
upon deleting them is spanned by their Gysin classes. These
are invariant because the lift fixes the branches pointwise.
The anti-invariant class $[\omega]$ therefore vanishes after
filling the branches.

Deleting finitely many points from a smooth surface gives no
kernel in degree two. It remains to fill the Du Val exceptional
curves. Again the kernel is spanned by the curve classes, as
one sees by first omitting their intersection points. The
configurations lift separately over each sheet. Indeed $t$ is
a unit near each Du Val point by normality and the formula
$h=\mathrm{const}\cdot t^l$, and it has a local analytic $d$th
root there. The integral of $\omega$ over each compact curve
is zero. Hence the coefficients of its class in the span of
these curves are annihilated by their negative definite
intersection matrix and are all zero.

\emph{A period between two singular fibres.}
Connect two singular values by a path in $\Gm$ avoiding all
others, or go once around zero returning to one singular value.
Lift the path to the $z$-cover and take small circles in the
fibres normal to the first section along this lift. The fibration
is smooth at the section, even at a singular value. The endpoint
circles lie in the respective tips on the actual endpoint sheets,
which may differ. Cap each circle by the complement of a small
disc in its tip, orienting the cap to cancel the boundary of
the cylinder. These tips miss the other section, so the result
is a compact cycle in $U$.
The caps lie on complex curves and contribute zero. By
the residue along the section the integral tends, up to a nonzero
constant, to
\[
      \int_{\text{path}}t^\alpha\,\dlog t
          =\frac{t_{\rm end}^\alpha-t_{\rm start}^\alpha}{\alpha},
\]
with the branch continued along the path. Since the class vanishes,
the loop of winding number one forces $\exp(2\pi i\alpha)=1$.
Together with $0<\alpha\le1$ this gives $\alpha=1$. The same
formula along a path with distinct endpoints now precludes two
singular values.
\end{proof}

\subsection{Descent in the toric case}
If there is no singular value over $\Gm$, the pair $(W,D')$ is
toric. Indeed over $\Gm$ the two sections give a product
coordinate since $\operatorname{Pic}(\Gm)=0$. The two other
fibres are chains between the sections, wholly in $D'$.
Contract vertical $(-1)$-curves to a ruled bundle, retaining
the final fibre at each end. These operations invert corner
blowups. An interior component meets its two neighbours, and
a section-bearing tip meets that section and its only neighbour.
The sections remain disjoint. They split the ruled bundle as
the projectivization of a sum of two line bundles. With the
two end fibres this is a toric pair, as is its refinement by
corner blowups. No Du Val exceptional curve can occur, since
it would lie in a singular fibre over $\Gm$. Thus $W\to S'$
contracts only boundary curves. The torus maps each connected
fibre of this contraction into a fibre and descends by normality.
For $m=2$ the involution exchanges the sections and preserves
the end fibres, so on the dense torus it has the form
\[
            (t,u)\longmapsto(\epsilon t,Ct^j/u),\qquad
                 \epsilon=\pm1,\quad j\in\Z,\quad C\ne0 .
\]
The action $(t,u)\mapsto(s^2t,s^j u)$ commutes with it,
preserves the branch locus and scales $\tau^*\Psi$ with
weight $2l$. It therefore descends to $S$. For $m=1$ use
$(t,u)\mapsto(st,u)$, of weight $l$. The rational quotient
downstairs gives the required ruling by the torus argument
in Section~\ref{ruling}.

\subsection{One singular fibre and the return to the first boundary}
A singular fibre in $\Gm$ obstructs the preceding toric construction.
It also forces $\alpha=1$, so the root form upstairs is rational.
The possible involution can change its sign, but its square still
descends. This gives a condition on every divisorial valuation
of the original function field.

\begin{lemma}\label{quadratic}
If there is a singular value in $\Gm$, then
\eqref{halforders} holds on the original surface.
\end{lemma}
\begin{proof}
The winding-one period in the proof of Lemma~\ref{charge}
already gives $\alpha\in\Z_{>0}$. Hence there is a rational
two-form $R=c\,t^\alpha\Omega'$ with $R^b=\tau^*\Psi$.
For any deck transformation $\sigma$ the rational function
$\sigma^*R/R$ has $b$th power one, so is constant. Since the
group has order at most two, $R^2$ is invariant. Dividing by
the pullback of a squared rational volume frame shows that
$R^2$ descends to a rational bicanonical form $\Xi$ on $S$.
The generic point of the original surface was unchanged up to
the contraction under consideration. Thus, on its function
field and for every divisorial valuation $V$,
\[
           \Xi^b=\Psi^2,\qquad
           \tfrac1b\ord_V\Psi=\tfrac12\ord_V\Xi .
\]
This proves \eqref{halforders} without a parity restriction on $b$.
\end{proof}

We can now apply Proposition~\ref{rule} to the original surface
$S$, starting again on the initial resolution with strict
coefficients $\min(1,qN_i)$. Half-integrality, established on the
function field, is the only information we need from the index
cover. This supplies the missing ruling.

Different surfaces may have different rulings. Their compatibility
is already encoded in the ambient primitive on the original
resolution, by Lemma~\ref{corner}. We are thus free to establish
integrality and the label congruence one surface at a time.

\section{Integrality and cancellation on the ruling}\label{end}

We can now explain why the common primitive gives the correct
integers. On the ruled model a balanced curve with two ends
initially has no neutral punctures. All such punctures on a common
refinement arise by blowups or by adding ordinary marks. Their
residue ratios can therefore be computed starting from the three
integer rules in Section~\ref{moves}. Reversing the same operations
on the other side gives integrality on the original surface.

\subsection{Comparing the two models}
Fix $S$ and take the product $\PP^1\times B$ for the ruling of
Proposition~\ref{rule}, with the distinguished sections at their
coordinate points. If $S$ maps to $x$, take the smooth projective
model of the base $B$. Both surfaces are then proper over $\C$.
If $S$ maps to a curve, take its normalized Stein base $B$.
In this \emph{moving case} the two surfaces are proper and
birational over $B$, and we compute contributions only over
the points of $B$ above $x$. In either case the two regular
surfaces have a common smooth refinement by point blowups
\cite[Tag~0C5S]{Stacks}.

On the product mark the distinguished sections and finitely many
whole fibres. Include the values under all blowup centres on this
side, the vertical images of the original cuts and exceptional
curves, the fibres with label different from $e$ and, in the
moving case, the fibres over $x$. Include also the values where
the horizontal images meet, are singular or ramify over $B$.
Off these values the marked curves from both sides form a
disjoint union of smooth horizontal curves. Resolve the union
of the two sets of marks and both exceptional loci to SNC by
further point blowups over the marked values. Denote the
resulting common surface by $W$.

The two descriptions of the angular covers agree on $W$.
Use the same rational frames for $F,\Phi$ on the common function
field. Along any unmarked curve of label $e$ the pair of orders
is a multiple of $(N,\nu)$. Twisting the extension of $M$ by a
divisor supported on the finitely many such curves with nonzero
orders makes both orders zero there. Along a common marked
stratum the exponents agree modulo $(N,\nu)$. After removing
the corresponding powers of the local equations, the remaining
units differ by an $N$th power. Rescaling the root coordinate
as in Section~\ref{moves} identifies the covers equivariantly.

We verify the residue hypotheses of Lemma~\ref{corner} along
both sequences. On the original side keep every cut and every
exceptional curve marked, including those of label $e$.
Realize each surface blowup by blowing up the same point in the
ambient resolution. The strict intersection of the active
components is the surface blowup and the total divisor stays SNC.
The sum of the active labels is zero in $\Lambda$, giving
the three exceptional labels of Section~\ref{moves}.
At a general point of any unmarked branch the only ambient
components are the active ones. The primitive has a regular
representative there by Section~\ref{prim}, so its residue
vanishes on each sheet. This holds at every stage.

On the ruled side keep the distinguished sections and the full
inverse images of the marked fibres, including every exceptional
curve. Any unmarked branch through a blowup centre is then
horizontal and has zero residue by Proposition~\ref{rule}.
Only on $W$ do we add to each side the marks of the other side
that are still missing. By the preceding observations they
have label $e$ and zero residue. The SNC condition makes their
intersections with a balanced curve transverse and disjoint
from the other marks on that curve. Thus both sequences satisfy
Lemma~\ref{corner}. On $W$ they give the same ratios \eqref{k}
because the primitive on the common function field is intrinsic
modulo exact forms.

\subsection{Integrality on the ruled side}
In the moving case we need the following argument only over
the marked values above $x$. The ambient blowups still give
a log resolution there. Thus on the original side the balanced
curves on $W$ are disjoint and of the types in Section~\ref{prelim}.
Their neutral labels admit lifts by Proposition~\ref{neutralcorner}
and \eqref{compat}, with lift zero available for the final added
marks. The same holds at every stage on the ruled side. Indeed,
the blowup of a crossing of balanced curves would insert another
balanced curve between them, so a crossing would persist on $W$.
At a corner on a balanced curve $C$ the new neighbour has the
same defect as the old one and its label increases by $\ell_C$.
A smooth blowup on $C$ adds only a neutral puncture. Hence the
end types and the existence of lifts at neutral punctures follow
by reading the sequence backwards. For a one-ended curve
\eqref{surface-degree} supplies the required sum of the lifts.

For a two-ended curve we must prove that the \emph{actual ratios}
give such lifts. On the ruled side this curve first occurs as a
bundle fibre or as the exceptional of a corner blowup at two
opposite nonintegral defects. A balanced exceptional created at
a smooth point has only one end, of defect $-1$. In both
two-ended cases the curve starts with its two ends and no neutral
incidences. By Lemma~\ref{corner} a smooth blowup on $C$ gives
ratio $1$, a blowup at a neutral corner replaces $k$ by $k+1$,
and a final ordinary mark gives $0$. The corresponding labels
are $e+\ell_C$, $\ell_j+\ell_C$ and $e$, respectively, where
$\ell_j$ was the old neutral label. Induction therefore gives
\[
              k\in\Z,\qquad \ell_j=e+k\ell_C
                    \quad\text{in }\Lambda
\]
for each neutral incidence on a two-ended curve on $W$.

For such a curve coming from the original surface, reverse the
original sequence. First remove only the final
added marks, whose ratios are zero. At a reversed neutral corner
subtract $1$ from the ratio and $\ell_C$ from the label.
Reversing a smooth blowup on $C$ removes the incidence of
ratio $1$. Blowups at the ends do not change any neutral ratio.
This proves integrality and the label congruence on the original
surface. Since we used the ratios of the common primitive
throughout, \eqref{compat} still holds on all the incident
surfaces at once.

\subsection{The fibrewise cancellation}
\begin{proof}[Proof of the order bound in Theorem~\ref{main}]
Assume $b_{f,x}(-q)\ne0$. By Sections~\ref{ruling}--\ref{cover}
every relevant surface has the required ruling.
On the two-ended curves choose the integer lifts \eqref{k}, which
satisfy \eqref{compat} simultaneously by Lemma~\ref{corner}.
On the one-ended curves choose any integral solutions of
\eqref{compat}, which exist by Proposition~\ref{neutralcorner}.
The rules of Section~\ref{moves}, applied on the common refinement,
identify $A_x(S)$ with its value on the ruling.

\emph{Balanced fibres.}
On the product the unique section has label $-e$, or the two
section labels sum to zero, by the degree identities on a
general fibre. Let $C$ be a marked balanced fibre. Then
$d=-C^2=0$. With one section or with two nonneutral ends there
are no neutral incidences, so the end term in \eqref{reg}
contains $[d]_Q=[0]_Q=0$.

It remains to consider two sections of defects $1$ and $-1$.
Choose any admissible lift $k$ for the neutral section. The
end lift is $-k$, so with $Q=P_C$ the monomials are
$P_+=Q^k/L$ and $P_-=LQ^{-k}$. The two terms in \eqref{reg}
have the same factor $(L-1)[\mu_g]Q$. They cancel by
\eqref{one-neutral}, since
\[
        -\frac{[k]_Q}{1-P_+}+\frac{L[-k]_Q}{1-P_-}=0,
        \qquad [-k]_Q=-Q^{-k}[k]_Q .
\]
This uses the prescribed congruence class of $k$ even when it
does not contain zero.

\emph{The remaining fibres.}
Work over a stratification of the base trivializing the relevant
line bundles. The orders of $F$ at horizontal curves other than
the distinguished sections are multiples of $N$. After removing
an $N$th power we may therefore write $F=v(t)$ on the affine
line in the one-section case and $F=v(t)u^a$ on the punctured
line in the two-section case. Indeed, divide by the indicated
power of $u$ on the generic fibre and use that a degree-zero
divisor on $\PP^1_{\C(B)}$ is principal. The orders at the
sections are zero modulo $N$ in the first case and opposite
modulo $N$ in the second.

With one section, the affine line and its endpoint have the
same base cover $w^N=v(t)^{-1}$. With two sections put
$h=\gcd(N,a)$. On the open torus use
\[
      w^Nu^a=v(t)^{-1},\qquad \lambda=w^{N/h}u^{a/h},
      \qquad \lambda^h=v(t)^{-1}.
\]
A complementary monomial gives a punctured line with a character.
At both endpoints the same $h$-cover occurs, since in the two
coordinates $u$ and $u^{-1}$ the leading unit is $v(t)$.
Changes of frame alter it by an $h$th power. At a marked
nonbalanced fibre first remove the vertical order from $v(t)$,
use the resulting leading unit and replace $N$ in this calculation
by its gcd with the vertical order. The vertical weight is also
common to all the terms. Thus the respective base covers are
multiplied by
\[
              L+z(L)=0,\qquad L-1+z(P_1)+z(P_2)=0
                               \quad(P_1P_2=1).
\]
Thus cancellation holds over each stratum of the base separately,
including every marked fibre. In particular it holds over $x$
in the moving case. We have proved $A_x(S)=0$ for every $S$.

\emph{Returning to the zeta function.}
Equation \eqref{sum} gives $Z\in\mathcal F_{n-3}$.
Subtract the finite negative part of the Laurent expansion at
zero from each summand. The subtracted parts sum to zero since
$Z$ has no negative powers. Each remaining summand is regular
at zero, so clearing its denominators leaves a polynomial
numerator. Thus $m_q\le n-3$, proving the root assertion.
Now suppose $m_q\ge n-2$, so that $b_{f,x}(-q)=0$.
By the comparison of Bernstein roots modulo $\Z$ with the
monodromy of nearby cycles \cite[Theorem~2]{Kash},
\cite[\S7]{Mal}, the generalized $e^{-2\pi i q}$-eigensummand
is nonzero in every neighbourhood of $x$. It therefore has a
nonzero cohomology stalk at some point $y$ in that neighbourhood,
giving the asserted eigenvalue on a Milnor fibre.
Inverting the convention for monodromy leaves occurrence
unchanged by complex conjugation.
\end{proof}

\subsection{A single presentation and the specializations}
\begin{proof}[Completion of Theorem~\ref{main} and proof of Corollaries~\ref{threefold} and~\ref{applications}]
\emph{Simultaneous cancellation.}
So far we have optimized one ratio at a time. We may introduce
denominators of ratio one freely, since $b_{f,x}(-1)=0$.
This makes the denominators belonging to distinct remaining
ratios comaximal, allowing their cancellations to be combined.

Start with a finite resolution presentation. For each ratio other
than $1$ occurring in it, choose a presentation attaining $m_q$.
In the resulting finite collection of formulas replace every
denominator binomial of a given ratio $q\ne1$ by a common
multiple $D_q=1-L^{-a_q}T^{d_q}$ of that ratio, using a geometric
sum in the numerator. Let $e_q$ be the largest exponent of $D_q$
in these formulas. For a new ratio the initial presentation
already attains $m_q=0$.

Work in the ring $A$ of Section~\ref{terms} with $T$ and the
slope-one binomials inverted, \emph{before} imposing any balanced
relation. Distinct $D_q$ are comaximal. Indeed the relations $T^d=L^a$
and $T^{d'}=L^{a'}$ with $ad'\ne a'd$ force both $T$ and $L$
to have finite order in the common quotient. Some inverted
$1-(L^{-1}T)^j$ then vanishes, so the quotient is zero.
Thus the common numerator $Z\prod_q D_q^{e_q}$ is divisible
by $\prod_q D_q^{e_q-m_q}$. Divisibility for each $q$ follows
from its chosen formula, and the powers of the pairwise
comaximal ideals $(D_q)$ remain pairwise comaximal, so their
intersection is their product. These computations are valid with zero divisors
since binomials with constant term one are regular and the
localization embeds in Laurent series. Restore the slope-one
denominators and clear any negative powers as above. Since
$b_{f,x}(-1)=0$, this proves the simultaneous assertion. For
\(n=3\) the bound \(n-3\) is zero, giving
Corollary~\ref{threefold}.

\emph{Hodge--Deligne realization.}
Take the additive compactly supported Hodge--Deligne realization
of the invariant cohomology of each coefficient. It sends $L$ to
$uv$. Invariants of a finite group are exact over $\Q$,
and affine-bundle lifts have trivial action on the top compactly
supported cohomology of the affine fibres. Thus this realization
is linear over the Tate coefficients. On a cyclic cover in
\eqref{dl} its value is the realization of the base stratum,
by finite pushforward and averaging over the deck group.
After multiplying by \(uv-1\) one obtains the na\"ive
Hodge--Deligne zeta function, since the na\"ive resolution
formula has $(L-1)^{|J|}$ in place of $(L-1)^{|J|-1}$ and no covers.
Tate linearity suffices to apply this map coefficientwise
to any presentation \eqref{pres}. Adjoin the needed fractional
powers of $uv$ to $\C(u,v)$. At $T=\zeta(uv)^q$ the binomial
$1-(uv)^{-\nu}T^N$ vanishes precisely when $\nu/N=q$ and
$\zeta^N=1$, and its zero is then simple. Every finite pole
is of this form. Minimizing over presentations bounds the
order at each such point by $m_q$.

\emph{Topological specialization.}
Put $u=v=e^{w/2}$ and $T=e^{-sw}$. In the na\"ive resolution expression, each factor
$(L-1)P_i/(1-P_i)$ has limit $(\nu_i+N_i s)^{-1}$.
The constant term in $w$ is therefore
\[
 Z_{\mathrm{top},f,x}(s)=
 \sum_{\varnothing\ne J}\chi_c(E_J^\circ\cap\pi^{-1}(x))
                      \prod_{i\in J}(\nu_i+N_i s)^{-1}.
\]
This is the local topological zeta function. For an arbitrary
presentation take the constant Laurent coefficient of the
na\"ive Hodge--Deligne expression, since individual summands may
have negative powers of $w$. In the expansion
\[
 \frac{1}{1-e^{-(\nu+sN)w}}
   =\frac{w^{-1}}{\nu+sN}+\frac12+\frac{\nu+sN}{12}w+\cdots
\]
only the first coefficient can have a pole in $s$. The
numerators have polynomial coefficients in $s$, and only finitely
many products of coefficients contribute to degree zero in each
summand. Hence the order at $-q$ is bounded by the maximum count
of factors of ratio $q$ in the presentation, and therefore by
$m_q$.
\end{proof}


\begin{thebibliography}{99}
\bibitem{BCHM}
C.~Birkar, P.~Cascini, C.~D.~Hacon and J.~McKernan,
\emph{Existence of minimal models for varieties of log general type},
J. Amer. Math. Soc. \textbf{23} (2010), 405--468.
\bibitem{BSZ}
N.~Budur, Q.~Shi and H.~Zuo,
\emph{The monodromy conjecture for remarkable poles},
\href{https://arxiv.org/pdf/2611.30999}{arXiv:2611.30999}.
\bibitem{dFKX}
T.~de Fernex, J.~Koll\'ar and C.~Xu,
\emph{The dual complex of singularities},
Adv. Stud. Pure Math. \textbf{74} (2017), 103--129.
\href{https://arxiv.org/pdf/1212.1675}{arXiv:1212.1675}.
\bibitem{DL}
J.~Denef and F.~Loeser,
\emph{Geometry on arc spaces of algebraic varieties},
European Congress of Mathematics, Vol.~I, Progr. Math. \textbf{201},
Birkh\"auser, 2001, 327--348, \href{https://arxiv.org/abs/math/0006050}{arXiv:math/0006050}.
\bibitem{E}
A.~Esterov, \emph{The monodromy conjecture for high order poles,
and norms of residue antiderivatives},
\href{https://arxiv.org/pdf/2610.22111}{arXiv:2610.22111}.
\bibitem{GLM}
G.~Guibert, F.~Loeser and M.~Merle,
\emph{Iterated vanishing cycles, convolution, and a motivic analogue
of a conjecture of Steenbrink},
Duke Math. J. \textbf{132} (2006), 409--458.
\href{https://arxiv.org/abs/math/0312203}{arXiv:math/0312203}.
\bibitem{Kash}
M.~Kashiwara, \emph{Vanishing cycle sheaves and holonomic systems
of differential equations}, in Algebraic Geometry (Tokyo/Kyoto, 1982),
Lecture Notes in Math. \textbf{1016}, Springer, 1983, 134--142.
\bibitem{K}
J.~Koll\'ar, with S.~J.~Kov\'acs,
\emph{Singularities of the Minimal Model Program},
Cambridge Tracts in Math. \textbf{200}, Cambridge University Press, 2013.
\bibitem{KM}
J.~Koll\'ar and S.~Mori, \emph{Birational geometry of algebraic varieties},
Cambridge Tracts in Math. \textbf{134}, Cambridge University Press, 1998.
\bibitem{Mal}
B.~Malgrange, \emph{Polyn\^omes de Bernstein--Sato et cohomologie
\'evanescente}, Ast\'erisque \textbf{101--102} (1983), 243--267.
\bibitem{NX}
J.~Nicaise and C.~Xu, \emph{Poles of maximal order of motivic zeta functions},
Duke Math. J. \textbf{165} (2016), 217--243.
\href{https://arxiv.org/pdf/1403.6792}{arXiv:1403.6792}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/0C5S}{Tag~0C5S}.
\end{thebibliography}
\end{document}